\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{tikz}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\NN}{\mathbb N}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\LL}{\mathcal L}
\newcommand{\PPB}{\mathcal P}
\newcommand{\BB}{\mathcal B}
\newcommand{\WW}{\mathcal W}
\newcommand{\MM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\newcommand{\fS}{\mathfrak S}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fm}{\mathfrak m}

\newcommand{\sP}{\mathsf P}
\newcommand{\sL}{\mathsf L}
\newcommand{\bW}{\mathbb W}
\newcommand{\tH}{\widetilde H}
\newcommand{\tK}{\widetilde K}
\newcommand{\tF}{\widetilde F}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\PFH}{PFH}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\sort}{sort}
\DeclareMathOperator{\ch}{ch}

\newcommand{\Yd}[2]{\begin{tikzpicture}[x=6.5pt,y=6.5pt,baseline=(current bounding box.center)]
 \foreach \r [count=\i] in {#1} {
   \ifnum\i=#2\relax\fill[blue!30] (0,-\i+1) rectangle (\r,-\i);\fi
   \foreach \j in {1,...,\r} {\draw[line width=.45pt] (\j-1,-\i+1) rectangle (\j,-\i);}
 }\end{tikzpicture}}

\title{Lapointe's positivity conjecture with one distinguished variable}
\author{Milo Bechtloff Weising}
\author{Leo Herr}
\address{Department of Mathematics, Virginia Tech, 225 Stanger Street,
Blacksburg, VA 24061, USA}
\email{herr@vt.edu}
\author{Daniel Orr}
\address{Department of Mathematics, Virginia Tech, 225 Stanger Street,
Blacksburg, VA 24061, USA}
\email{dorr@vt.edu}
\hypersetup{pdfauthor={Milo Bechtloff Weising, Leo Herr, Daniel Orr}}

\begin{document}

\begin{abstract}
We prove the one-distinguished-variable case of Lapointe's positivity
conjecture. We identify the modified partially symmetric Macdonald
polynomial with the graded character of a fiber of the bundle of marked
colorings on a parabolic flag Hilbert scheme. We construct a parabolic
Demazure flag on this fiber, so that Lapointe's coefficients are the graded
multiplicities of its quotients. The proof uses a splitting theorem of
Guo, Kang, Su and Xiong and a matrix factorization on the locus where the
marked point lies in the support of the smaller subscheme.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The statement}
Lapointe conjectured that the Macdonald positivity theorem extends to
functions that are symmetric in all but \(m\) distinguished variables
\cite[Conj.~28]{Lap}. Lapointe and Pena proved the specialization at
\(t=1\) for all \(m\) \cite{LP}.

\begin{theorem}\label{thm:positivity}
For one distinguished variable, Lapointe's coefficients
\(K_{\Omega\Lambda}(q,t)\) belong to \(\NN[q,t]\) for every pair of
indices \(\Omega,\Lambda\) of the same degree.
\end{theorem}

Write \(y\) for the distinguished variable and \(X\) for the symmetric
alphabet. We record Lapointe's input index \((a;\lambda)\) by the pair
\(\Lambda=(\nu\subset\tau)\), with \(\nu=\sort(a,\lambda)\),
\(\tau=\sort(a+1,\lambda)\), and \(|\tau|=|\nu|+1=n\). We use the
normalization
\[
 n(\tau)=\sum_i(i-1)\tau_i,\qquad
 \tK_{\Omega\Lambda}(q,t)=t^{n(\tau)}K_{\Omega\Lambda}(q,t^{-1}),\qquad
 \tF_\Lambda=\sum_\Omega\tK_{\Omega\Lambda}s_\Omega .
\]
Here \(s_\Omega(X\mid y)\) is Lapointe's Schur function, which is independent
of \(t\) for \(m=1\) \cite[Rem.~14 and Def.~20]{Lap}. The output indices are
\(\Omega=(c-1;\theta\smallsetminus c)\), with \(\theta\vdash n\) and \(c\)
a distinct part size of \(\theta\).

\subsection{The structure of the proof}
Over a configuration of distinct points, the coloring space is a tensor
product with one copy of a color space for each point. At the mark that
factor is restricted to a fixed line (Figure~\ref{fig:colorings}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
  \begin{scope}
    \node[font=\small\bfseries] at (2,2.55) {(a) off \(E\)};
    \draw[black!50] (-0.2,0) -- (4.2,0) node[right,black] {\(D\)};
    \foreach \p/\lab in {(0.6,1.6)/V,(1.9,0.9)/V,(3.4,1.9)/V,(1.2,-0.9)/V}
      { \fill \p circle (2pt); \node[above right=-1pt] at \p {\(\lab\)}; }
    \fill[blue!60!black] (2.9,0) circle (2.4pt);
    \node[blue!60!black,below=2pt] at (2.9,0) {\(p\colon\ \ell\)};
  \end{scope}
  \begin{scope}[xshift=6.3cm]
    \node[font=\small\bfseries] at (2,2.55) {(b) a general point of \(E\)};
    \draw[black!50] (-0.2,0) -- (4.2,0) node[right,black] {\(D\)};
    \foreach \p in {(0.6,1.6),(1.9,0.9),(3.4,1.9),(1.2,-0.9)}
      { \fill \p circle (2pt); \node[above right=-1pt] at \p {\(V\)}; }
    \draw[blue!60!black,line width=.8pt] (2.9,0) circle (4.2pt);
    \fill (2.9,0) circle (2pt);
    \draw[->,black!60] (3.5,0.75) node[above right=-2pt,black] {\(p\in\operatorname{Supp}I_{n-1}\)} -- (3.05,0.15);
  \end{scope}
\end{tikzpicture}
\caption{Marked colorings. (a) Off the divisor \(E\) the points of \(I_n\) are
the points of \(I_{n-1}\) and the mark \(p\in D\). At distinct points the fiber of
\(\WW\) is \(V^{\otimes n}\), one factor for each point, and \(M_x=\ell\otimes
V^{\otimes(n-1)}\) restricts the factor at the mark to the line \(\ell\).
(b) On \(E\) the mark collides with a point of \(I_{n-1}\); the sheaf \(\MM\) is
defined by the same condition on the two sheets through the collision
(Proposition~\ref{prop:modification}).}
\label{fig:colorings}
\end{figure}
 Section~\ref{sec:setting} extends this
construction to collisions and states the geometric result
(Theorem~\ref{thm:intro}). At the torus-fixed point indexed by \(\Lambda\),
the fiber of marked colorings has character \(y\,\tF_\Lambda\). Its
filtration by parabolic Demazure modules realizes the coefficients in
\[
 y\,\tF_\Lambda=\sum_{\theta,c}\tK_{(c-1;\theta\smallsetminus c),\Lambda}\,
 \ch D_c(\theta),
\]
where \(D_c(\theta)\) is defined in Section~\ref{sec:pmod}. The grading
bounds in Corollary~\ref{cor:DFformula} then give positivity in the
original normalization.

The proof proceeds by two inductions on \(n\). Both use the divisor
where the mark lies in the support of the smaller subscheme. At a fixed
point where \(\nu\) has \(r\) corners, its transverse equation is a
determinant of size \(r\). The resolution that records a kernel line
has fiber \(\PP^{r-1}\) at that point (Corollary~\ref{cor:model}).
The pair \((2,1)\subset(2,2)\) gives a projective line in the smallest
possible degree.

\emph{Part I.} We prove that marked colorings form a subbundle and
compute their fixed-point characters (Theorem~\ref{thm:main}). The
splitting argument of Guo, Kang, Su and Xiong extends to invariant and
alternating parts of unions of isospectral sheets (Theorem~\ref{thm:loosen}).
The resulting direct images and an identity for alternating ideals
give the subbundle statement. Localizing the raising sequence gives
the fixed-point character.

\emph{Part II.} To construct the Demazure filtration, we show that
the dimension of the intersection of the marked fiber with each
dominance truncation is constant. The induction starts from the
lower-level flags along \(\PP^{r-1}\), whose pieces split into dual
tilting summands (Theorem~\ref{thm:addT}). Near a fixed point, the
colorings, the marked colorings and their multiplicity bundles are
modifications of bundles of the lower level along the divisor, by
subbundles on its resolution. Modifications by subbundles of tilting
type are locally free, and their intersections with sub-modifications are again
modifications (Lemma~\ref{lem:mod}); a rank criterion
(Proposition~\ref{prop:criterion}) then gives the constancy
(Theorem~\ref{thm:mid}). Figure~\ref{fig:structure} shows how
the pieces fit together.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=stealth,
  box/.style={draw=black!55,rounded corners=2pt,align=center,inner sep=3.5pt,
    text width=5.5cm,fill=white},
  res/.style={box,draw=blue!55!black,fill=blue!6,line width=.7pt},
  arr/.style={->,line width=.5pt,draw=black!70}]
  \node[font=\small\bfseries] at (0,-0.75) {Part I};
  \node[font=\small\bfseries] at (9.2,-0.75) {Part II};
  \node[box] (lm) at (0,-1.6) {local model at a fixed point: \(E\) is
    determinantal (Prop.~\ref{prop:model}, Cor.~\ref{cor:model})};
  \node[box] (gk) at (0,-3.15) {splitting on \(\PP^{r-1}\) \cite[Thm.~B]{GKSX};
    direct images, Thm.~\ref{thm:loosen} (uses (A) at the levels \(<n\))};
  \node[box,text width=2.4cm] (alt) at (4.6,-3.95) {alternating identity, Thm.~\ref{thm:altid}};
  \node[res] (A) at (0,-4.75) {(A) at level \(n\), Thm.~\ref{thm:tighten}};
  \node[res] (B) at (0,-6.1) {(B) at level \(n\):\\ raising sequence,
    Thm.~\ref{thm:raise}, Cor.~\ref{cor:reduction}};
  \node[box] (fl) at (9.2,-1.6) {flag pieces on \(\Psi_\nu\) lie in \(\operatorname{add}(\mathfrak T^\vee)\),
    Thm.~\ref{thm:addT} (uses (DF) at level \(n-1\))};
  \node[box] (lay) at (9.2,-3.15) {modifications along \(E\) by bundles on \(\cT\)
    (Lemmas~\ref{lem:mod} and~\ref{lem:coker})};
  \node[res] (DF) at (9.2,-4.75) {(DF) at level \(n\), Thm.~\ref{thm:mid}};
  \node[res] (C) at (9.2,-6.1) {(C): Demazure flag, Thm.~\ref{thm:DF};
    positivity, Cor.~\ref{cor:DFformula}};
  \draw[arr] (lm) -- (gk);
  \draw[arr] (gk) -- (A);
  \draw[arr] (alt.south west) -- (A.north east);
  \draw[arr] (A) -- (B);
  \draw[arr] (gk.west) -- ++(-0.3,0) |- (B.west);
  \draw[arr] (fl) -- (lay);
  \draw[arr] (lay) -- (DF);
  \draw[arr] (DF) -- (C);
  \draw[arr] (lm.east) -- (lay.west);
  \draw[arr] (A.east) -- (DF.west);
  \draw[arr] (B.east) -- (C.west);
\end{tikzpicture}

\caption{The structure of the proof at the level \(n\). The shaded boxes are the
four statements of Theorem~\ref{thm:intro}.}
\label{fig:structure}
\end{figure}

\setcounter{tocdepth}{1}
\tableofcontents

\section{The setting}\label{sec:setting}

\emph{Parabolic flag Hilbert schemes.} Let \(n\ge1\) and
\(P_1=\PFH_{n,n-1}\), the scheme of pairs \((I_{n-1}\supset I_n)\) of ideals of
colength \(n-1\) and \(n\) in \(\CC[x,y]\) such that \(I_{n-1}/I_n\) is
supported at a point \(p\), the \emph{mark}, of the line \(D=\{y=0\}\).
The unrestricted nested Hilbert scheme is smooth and irreducible of
dimension \(2n\) by the theorem of Cheah and Tikhomirov \cite[Prop.~3.5.2]{Hai}. Translation in the \(y\)-direction identifies
it with \(P_1\times\CC\), so \(P_1\) is smooth and irreducible of dimension
\(2n-1\). All the
schemes below are invariant under translation, and their parts where the
mark lies on \(D\) are slices of the corresponding schemes with the mark
anywhere in the plane; we use the same notation for both. Let \(\PPB\) and
\(\PPB^-\) be the pullbacks of the Procesi bundles of \(\Hilb_n\) and
\(\Hilb_{n-1}\), let \(Z=\Spec\PPB\) and \(W=\Spec\PPB^-\), and let
\(W_i=j_i(W)\subset Z\) be the sheet obtained by inserting the mark in
position \(i\), and write \(\Xi_i\colon\PPB\to\PPB^-_{(i)}\) for restriction.
The schemes \(Z\) and \(W\) are finite flat over \(P_1\): the isospectral Hilbert
scheme is Cohen--Macaulay \cite[Thm.~3.1]{Hai} and finite over the smooth Hilbert
scheme, hence flat over it.
Their generic fibers are reduced, so both are reduced. Insertion is a
closed embedding because the coordinates of the remaining points generate
\(\OO_W\), and the sheets cover \(Z\). Thus \(\Xi=(\Xi_i)\) is injective.
Let \(\LL_1=I_{n-1}/I_n\), let
\(s\colon\LL_1\to\OO\) be evaluation at \(p\), and let \(E\) be its zero
scheme. Evaluation of a section of \(I_{n-1}\) at the
\(i\)-th point of the ordered support descends to \(\LL_1\) and vanishes on
every sheet except possibly \(W_i\). Multiplication by this evaluation
defines \(\Xi'_i\colon\PPB^-_{(i)}\otimes\LL_1\to\PPB\), since a lift of
zero on \(W_i\) gives a product vanishing on all sheets.
Thus \(\Xi_i\Xi'_i=s\) and \(\Xi_l\Xi'_i=0\) for \(l\ne i\). For
\(\Xi'=\sum_i\Xi'_i\) we get \(\Xi\Xi'=s\), and
\(\Xi'\Xi=s\) because \(\Xi\) is injective; so \((\Xi,\Xi')\) is a matrix
factorization of \(s\). Let \(\BB\) and \(\BB^-\) be the pullbacks of the
tautological bundles, so that \(\BB^-=\OO[x,y]/I_{n-1}\) and
\(\LL_1\subset\BB\) with \(\BB/\LL_1=\BB^-\).

\emph{Fixed points.} The fixed points of the torus \(T\) are the pairs
\(\Lambda=(\nu\subset\tau)\) of partitions of \(n-1\) and \(n\) that differ by a
box \(b\). There the fibers of \(\PPB\) and \(\PPB^-\) are the Garsia--Haiman
rings \(R_\tau\) and \(R_\nu\), the fiber of \(\Xi_i\) is the map
\(\res_i\colon R_\tau\to R_\nu\) that sets the coordinates of the \(i\)-th
point to zero, with kernel \(\fp_i\), the fiber of \(\Xi'_i\) is
multiplication by the monomial \(\xi_i\) of the box \(b\) in the coordinates
of the \(i\)-th point, and the fiber of \(\LL_1\) has weight \(\omega_b\). The
functions \(x\) and \(y\) have weights \(q\) and \(t\), so a box in row \(i\)
and column \(j\) has weight \(\omega=q^{j-1}t^{i-1}\).
The apolar presentation of \(R_\tau\) \cite[Prop.~3.7.3]{Hai} shows that
\(\Xi'_i\) is injective on the fixed fibers: the differential operator
\(\xi_i(\partial)\) takes the alternant for \(\tau\) to a nonzero scalar
multiple of the alternant for \(\nu\). The locus where \(\Xi'_i\) drops
rank is closed and \(T\)-stable, so it is empty by the following lemma.
Hence \(\Xi'_i\) is injective on every fiber. Its image equals the
ideal of \(\bigcup_{l\ne i}W_l\), since it is a subbundle contained in
that ideal and both agree generically.

\begin{lemma}\label{lem:fixedpts}
Every nonempty closed \(T\)-stable subset of \(P_1\) contains a fixed point.
\end{lemma}

\begin{proof}
Choose a one-parameter subgroup \(\gamma\) of \(T\) such that
\(\lim_{s\to0}\gamma(s)P=0\) for every point \(P\) of the plane, generic so that its
fixed points in \(P_1\) are the fixed points of \(T\). Since
\(P_1\subset\Hilb_{n-1}\times\Hilb_n\) is projective over the product of two
symmetric products of the plane, which \(\gamma\) contracts to the origin,
\(\lim_{s\to0}\gamma(s)z\) exists for every \(z\in P_1\) and is a fixed point; it
lies in every closed \(\gamma\)-stable set containing \(z\).
\end{proof}

\emph{Running example.} Take \(\nu=(2,1)\) and \(\tau=(2,2)\), so the
Lapointe index is \((1;(2))\). The added box \(b\) is in row \(2\), column
\(2\), with weight \(qt\). The ideals are \(I_\nu=(x,y)^2\) and
\(I_\tau=(x^2,y^2)\). The two removable boxes of \(\nu\) have weights
\(q\) and \(t\), corresponding to the classes of \(x\) and \(y\).

\begin{lemma}\label{lem:marked-divisor}
For \(n\ge2\), \(E\) is reduced and irreducible. Over its generic point
the smaller subscheme is reduced. There every point of \(Z\) is on two
sheets and their scheme-theoretic intersection on either sheet is cut out
by \(s\).
\end{lemma}

\begin{proof}
Write \(m=n-1\). The nested Hilbert scheme is the projectivization of the
universal ideal on \(\Hilb_m\times\CC^2\) \cite{ES}. Over a pair \((I_m,p)\)
where the subscheme has length \(k\) at \(p\), the fiber is
\(\PP^{g-1}\) for the minimal number \(g\) of local generators of \(I_m\).
Brian\c con's theorem gives dimension at most \(2(m-k)+(k-1)+1=2m-k\)
for the locus of such pairs with \(p\in D\). For \(k=1\) we have \(g=2\);
for \(k\ge2\) we have \(g\le k\), by the bound \(g(g-1)/2\le k\)
\cite[Prop.~3.5.3]{Hai}, as \(g-1\) is the dimension of the socle at \(p\).
Thus \(k\ge2\) contributes dimension at most
\(2m-1\), while \(E\) is Cartier of dimension \(2m\). The \(k=1\) locus is
irreducible, with general \(I_m\) reduced. There the local model is the
blowup for two colliding points, and \(s\) cuts out its reduced exceptional
divisor. Hence \(E\) is irreducible and generically reduced, and is
reduced because it is Cartier on a smooth scheme.

At a general point over \(E\), each ordering has exactly two positions
equal to the mark, giving the two sheets through it. By the description
of the ideal of the other sheets as \(\operatorname{im}\Xi'_i\), its
restriction to \(W_i\) is \(s\PPB^-_{(i)}\). This identifies the
intersection scheme, which is reduced because \(W\) is étale there.
\end{proof}

\emph{Marked colorings.} Let \(V=\ell\oplus V'\) with \(\ell=\CC e_1\) a line
and \(\dim V'\ge n\), let \(\sP\subset GL(V)\) be the stabilizer of \(\ell\),
with Levi subgroup \(\sL=GL(\ell)\times GL(V')\), and let
\(\bW_n(X)=(X\otimes V^{\otimes n})^{\fS_n}\) for an \(\fS_n\)-module \(X\). Put
\(\WW=\bW_n(\PPB)\) and \(\WW^-=\bW_{n-1}(\PPB^-)\), and let
\(\Xi_V=\bW_n(\Xi)\colon\WW\to V\otimes\WW^-\) and
\(\Xi'_V=\bW_n(\Xi')\colon V\otimes\WW^-\otimes\LL_1\to\WW\), which
separate the color of the mark. The sheaf of marked colorings is
\[
 \MM=\Xi_V^{-1}(\ell\otimes\WW^-)\subset\WW ,
\]
a sheaf of \(\sP\)-modules whose general fiber is \(\ell\otimes
V^{\otimes(n-1)}\subset V^{\otimes n}\). Let \(M_x\subset W_x\) be the image of
its fiber at a point \(x\), and \(M_\Lambda\subset W_\tau=\bW_n(R_\tau)\) at a
fixed point. Its decomposition under \(GL(\ell)\) is
\[
 \MM=\bigoplus_{j=1}^n\ell^j\otimes\bW'_{n-j}(\MM_j),\qquad
 \MM_j=(\fa^{([n-j])})^{\fS_j},
\]
where \(\fa^{(C)}\) is the ideal of the union \(Y_C=\bigcup_{i\in C}W_i\) of
sheets, \(\fS_j\) permutes the last \(j\) positions, and \(\bW'\) uses \(V'\)
in place of \(V\). Indeed, a weight-\(j\) invariant tensor is determined
by the component with the last \(j\) slots in \(\ell\); the defining
condition of \(\MM\) says that this component vanishes on each
\(W_i\) for \(i\le n-j\). We call \(j\) the \emph{weight}.
The sheaf \(\MM\) is reflexive, as it is the kernel of a map of vector bundles.

\emph{Dominance truncations.} At each degree fix a total order \(\ge\) on
partitions refining dominance, denoted \(\trianglerighteq\). For
\(\kappa\vdash n\), let \(W_{x,\ge\kappa}\) be the sum of the
\(GL(V)\)-isotypic components of \(W_x\) indexed by partitions
\(\kappa'\ge\kappa\). Intersecting with \(M_x\) gives a filtration of
the marked fiber. Its successive quotients measure the contributions of
the individual Schur types.

For a part size \(c\) of \(\theta\), let \(D_c(\theta)\) be the
parabolic Demazure module generated in the Schur module \(S_\theta(V)\)
by an extremal weight vector of weight \((c,\theta\smallsetminus c)\).
Section~\ref{sec:pmod} gives its description and character.

\begin{theorem}[Geometric form]\label{thm:intro}
For every \(n\ge1\) the sheaf \(\MM\) of marked colorings on
\(\PFH_{n,n-1}\) satisfies the following properties.
\begin{enumerate}
\item[(A)] \(\MM\) is a subbundle of \(\WW\).
\item[(B)] At every fixed point \(\Lambda=(\nu\subset\tau)\) the fiber
\(M_\Lambda\) has graded character \(y\,\tF_\Lambda(X\mid y)\).
\item[(DF)] At every point \(x\) and for every \(\kappa\vdash n\),
\(\dim(M_x\cap W_{x,\ge\kappa})\) takes its generic value.
\item[(C)] At every fixed point \(M_\Lambda\) has a filtration by graded
\(\sP\)-submodules whose quotients are graded shifts of parabolic Demazure
modules. The graded multiplicity of \(D_c(\theta)\) is
\(\tK_{(c-1;\theta\smallsetminus c),\Lambda}\).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main} proves (A) and (B), and
Corollary~\ref{cor:DFall} proves (DF) and (C).

Condition (A) in weight \(j\) is equivalent to local freeness of
\((\PPB/\fa^{([n-j])})^{\fS_j}\), since \(\bW'_{n-j}\) is exact and its
weight space with \(n-j\) distinct colors recovers the coefficient sheaf.

\begin{proposition}\label{prop:modification}
Restriction through \(\Xi_V\) identifies \(\MM=\ell\otimes\MM'\), where
\(\MM'\subset\WW^-\) consists of the sections whose color at the mark
on \(E\) lies in \(\ell\). In weight \(j-1\), its coefficient sheaf is the
\(\fS_{j-1}\)-invariant ideal in \(\PPB^-\) of the reduced locus where
one of the first \(n-j\) points equals the mark. In particular
\(s\WW^-\subset\MM'\).
\end{proposition}

\begin{proof}
Restrict \(\MM_j\) to \(W_n\). Invariance determines its restriction to
all remaining sheets, so the map is injective. Its image vanishes where
one of the first \(n-j\) points equals the mark. Both sheaves are
reflexive. For the ideal on \(W_n\), every component of the vanishing
locus dominates \(E\): the inverse image of \(E\) is pure of codimension
one, and at the generic point of each component precisely one position
equals \(p\). If another position equals \(p\) at a special point of that
component, exchanging the two positions fixes the point and carries the
component to one with the required index. Sections therefore extend
across codimension two in the ambient bundle \(\PPB^-\), and their
vanishing on the reduced locus extends as well.

To compare along \(E\), work étale locally at its generic point.
A section of the invariant ideal gives zero on \(W_i\) for \(i\le n-j\),
and its translates give sections on the last \(j\) sheets. On a pair
with exactly one index \(\le n-j\) the values agree by the defining
vanishing condition. On a pair with both indices \(>n-j\), the
transposition exchanges the sections and acts trivially on their reduced
intersection. By Lemma~\ref{lem:marked-divisor} these sections glue.
Applying \(\bW'_{n-j}\) to the coefficient sheaves then gives the
identification. Multiplication by \(s\) vanishes on each indicated locus.
\end{proof}

\emph{One level down.} At the level \(m\) we use \(A=\Hilb_m\times\CC^2\), the
universal family \(U\subset A\), with ideal \(\mathcal I\) and dualizing sheaf
\(\kappa\), and the nested Hilbert scheme \(\Hilb_{m-1,m}=\PP(\kappa)\)
\cite{ES}, with \(\alpha\colon\Hilb_{m-1,m}\to U\) sending
\((I_{m-1}\supset I_m)\) to \(I_m\) and the support of \(I_{m-1}/I_m\), and with
\(\mathsf p\colon\Hilb_{m-1,m}\to\Hilb_m\) and \(\mathsf q\colon\Hilb_{m-1,m}\to\Hilb_{m-1}\).
The fiber of \(\alpha\) over \(u=(I,p)\) is the projective space of lines in the
socle of \(\CC[x,y]/I\) at \(p\). Up to the translation in the direction of
\(y\), \(\Hilb_{m-1,m}\) is \(\PFH_{m,m-1}\times\CC\); we use the notation
\(\PPB,\WW,\MM,\fa^{(C)},Y_C,\Xi_i\) for it as well. Write
\(\BB_{m-1},\BB_m\) for the tautological bundles, \(\PPB_m\) for the Procesi
bundle of \(\Hilb_m\) and \(\PPB_{(m)}=\mathsf p^*\PPB_m\) for its pullback,
\(X_m\) for the isospectral Hilbert scheme with ordered points \(P_i=(x_i,y_i)\),
and \(\mathcal J\subset\CC[\mathbf x,\mathbf y]\) for the ideal of the diagonals.

\subsection{The raising identity}\label{ssec:raising-id}
Write \(A(\nu)\) and \(R(\nu)\) for the addable and removable boxes of
\(\nu\), and put \(v_c=qt\omega_c\) for \(c\in R(\nu)\).

\begin{lemma}\label{lem:raising-id}
For \(b\in A(\nu)\),
\[
 \widetilde F_{(\nu\subset\nu+b)}(X\mid y)
 =\omega_b\widetilde H_\nu[X+y]
 +y\sum_{c\in R(\nu)}\zeta_{b,c}\,
 \widetilde F_{(\nu-c\subset\nu)}(X\mid y),
 \qquad
 \zeta_{b,c}=\frac{\prod_{x\in A(\nu)\setminus\{b\}}(1-v_c/\omega_x)}
      {\prod_{d\in R(\nu)\setminus\{c\}}(1-v_c/v_d)}.
\]
\end{lemma}

\begin{proof}
Use the Carlsson--Gorsky--Mellit isomorphism \(\Phi_{\rm CGM}\) in the
conventions of \cite{GO,OBW}. The partition attached to \(I_\tau\)
in these conventions is \(\tau'\); the weights on our diagrams are
still \(q^{j-1}t^{i-1}\). On the polynomial representation in marked
rank \(k=0,1\), set
\[
 \mathcal A_k f=f[-X-t^{-1}Y\mid y;q^{-1},t^{-1}],
 \qquad Y=0\ (k=0),\quad Y=y\ (k=1).
\]
For the skyscraper classes,
\begin{equation}\label{eq:raising-normalization}
 \mathcal A_0\Phi_{\rm CGM}([I_\nu])=\widetilde H_\nu[X],
 \qquad
 \mathcal A_1\Phi_{\rm CGM}([I_{\nu\subset\tau}])=-\widetilde F_{(\nu\subset\tau)}.
\end{equation}
To check the normalization, write the marked index as
\((a;\lambda)\), so \(\nu=\operatorname{sort}(a,\lambda)\) and
\(\tau=\operatorname{sort}(a+1,\lambda)\), and put \(d=|\nu|\).
Lapointe normalizes the nonsymmetric Macdonald polynomials as Marshall
does \cite[\S2]{Lap}, and Goodberry--Orr as Haglund, Haiman and Loehr
do \cite[\S2.3]{GO}. Reversing the variables and the composition and
inverting \(q,t\) exchanges the two normalizations \cite[Prop.~6]{Alex}.
If the number of symmetric
variables is \(m'\), reversal conjugates \(T_i(t)\) to
\(T_{N-i}(t^{-1})^{-1}\). The reversed tail symmetrizer is therefore
\(t^{\binom{m'}2}\) times the head symmetrizer at \(t^{-1}\), by
applying both to \(1\). The same factor relates the denominators
in \cite[(4.2)]{Lap} and \cite[Def.~2.3]{GO}. The integral form of
\cite[Def.~2.4]{GO} is Goodberry's, and \cite[\S7, n.~2]{Lap} shows that
its hook products coincide with Lapointe's at the same parameters.
Their total \(q\)- and \(t\)-exponents are
\(e_q=n(\tau')\) and \(e_t=n(\nu)+d\), where
\(n(\sigma)=\sum_i(i-1)\sigma_i\). Indeed the marked circle contributes
\(a\) to the arm sum \(n(\nu')\), and the leg sum counts only ordinary
boxes in marked rank one. Thus the two integral forms satisfy
\[
 J^{\rm L}_{(a;\lambda)}(X\mid y;q,t)
   =(-1)^d q^{e_q} t^{e_t} J^{\rm G}_{(\lambda\mid a)}(X\mid y;q^{-1},t^{-1}).
\]
By \cite[Thm.~6.12]{OBW} and \cite[(4.2)--(4.3)]{GO},
\[
 \Phi_{\rm CGM}([I_{\nu\subset\tau}])
 =(-1)^{d+1}q^{-e_q}t^{-n(\tau)}t^{e_t}
 J^{\rm G}_{(\lambda\mid a)}[X/(t-1)\mid y;q,t^{-1}].
\]
The substitution \(\mathcal A_1\) takes \(X/(t-1)\) to
\((X+t^{-1}y)/(1-t^{-1})\). This is Lapointe's plethysm at
\(t^{-1}\) in tail coordinates, since his plethysm fixes \(y\)
and sends \(p_i[X+y]\) to \(p_i[X+y]/(1-t^i)\) \cite[(7.1)]{Lap}.
The two formulas give the marked equality in
\eqref{eq:raising-normalization}. In rank zero the same calculation
with \(Y=0\) and the ordinary hook product gives the first equality.

Put
\[
 F_x=\widetilde F_{(\nu\subset\nu+x)},\quad
 G_c=\widetilde F_{(\nu-c\subset\nu)},\quad
 D_x=\frac{\prod_{c\in R(\nu)}(1-\omega_x/v_c)}
           {\prod_{z\in A(\nu)\setminus\{x\}}(1-\omega_x/\omega_z)} .
\]
In raw fixed-point classes the \(d_+\) coefficient from rank zero is
\(-\omega_x d_{\nu+x,\nu}\), where
\[
 \omega_x d_{\nu+x,\nu}
 =\frac{\prod_{c\in R(\nu)}(1-v_c/\omega_x)}
        {\prod_{z\in A(\nu)\setminus\{x\}}(1-\omega_z/\omega_x)}.
\]
This is the exterior-power formula \cite[(5.3.2)]{CGM} with
\(1-(1-q)(1-t)B_\nu=\sum_z\omega_z-\sum_c v_c\), obtained by summing
over rows of the diagram. The \(d_+\) and \(d_-\) coefficients in
\cite[(3.2)--(3.3)]{GO}, together with
\((1-t)y=d_-d_+-d_+d_-\) at marked rank one
\cite[(3.1.6), with \(q,t\) exchanged]{CGM}, give the raw
coefficient of \(y\) as \(\omega_x d_{\nu+x,\nu}/(1-v_c/\omega_x)\).
The \(d_+\) operator at rank zero substitutes \(X+(t-1)y\) for \(X\)
\cite[\S3.2]{GO}. Under \(\mathcal A_1\) this becomes the substitution
of \(X+y\) in \(\mathcal A_0 f\). Applying
\eqref{eq:raising-normalization} and inverting the weights in the
raw coefficients gives
\[
 \widetilde H_\nu[X+y]=\sum_{x\in A(\nu)}D_x F_x,\qquad
 yG_c=\sum_{x\in A(\nu)}\frac{D_x}{1-\omega_x/v_c}F_x.
\]

Fix \(b\in A(\nu)\). The rational function
\[
 R_b(z)=
 \frac{\prod_{x\in A(\nu)\setminus\{b\}}(1-z/\omega_x)}
      {\prod_{c\in R(\nu)}(1-z/v_c)}
\]
has partial fractions \(\omega_b+\sum_c\zeta_{b,c}/(1-z/v_c)\). Its value
at infinity is \(\omega_b\) because
\(\prod_{x\in A(\nu)}\omega_x=\prod_{c\in R(\nu)}v_c\); the latter
identity follows by matching \(q\)- and \(t\)-exponents along the
boundary of \(\nu\). Since \(D_x R_b(\omega_x)=\delta_{x,b}\),
the desired formula follows from the two identities above.
\end{proof}

\emph{Running example, continued.} For \(\nu=(2,1)\) and the box \(b\) of weight
\(qt\), the removable boxes of \(\nu\) have weights \(q\) and \(t\), with
\(\nu-c=(1,1)\) and \((2)\) respectively, and
\[
 \zeta_{b,q}=\frac{(1-t)(1-q^2/t)}{1-q/t},\qquad
 \zeta_{b,t}=\frac{(1-q)(1-t^2/q)}{1-t/q},\qquad
 \zeta_{b,q}+\zeta_{b,t}=1-qt .
\]
Applying Lemma~\ref{lem:raising-id} at the levels \(2\) and \(3\) gives
\(\tF_{((1,1)\subset(2,1))}=y^2+(q+t)ys_1+qs_2+qts_{11}\) and
\(\tF_{((2)\subset(2,1))}=y^2+(q+t)ys_1+ts_2+qts_{11}\), and then
\[
 \tF_{((2,1)\subset(2,2))}=y^3+(q+t+qt)\,y^2s_1
 +y\big((q^2+qt+t^2)s_2+qt(1+q+t)s_{11}\big)+qt\,\tH_{(2,1)}[X].
\]
At \(q=t=1\) this is \((y+s_1)^3\), the character of
\(\ell\otimes V^{\otimes3}\) divided by \(y\), as it must be.

\part*{Part I. The subbundle and character statements}

\section{Unions of sheets and linkage}\label{sec:link}
For \(C\subset[n]\), let \(\fa^{(C)}\subset\PPB\) be the ideal of
\(Y_C=\bigcup_{i\in C}W_i\). Since \(\Xi\) is injective,
\(\fa^{(C)}\cap\fa^{(C^c)}=0\). Over the complement of \(E\), the
matrix factorization identifies \(\PPB\) with the product of the
algebras \(\PPB^-_{(i)}\), and the two ideals are complementary
direct factors. Since each restriction \(\Xi_i\) takes values in a
vector bundle, this proves the annihilator identity
\[
 \operatorname{Ann}_{\PPB}(\fa^{(C)})=\fa^{(C^c)}.
\]
Write \(\OO(1)=\det\BB\). The sign-equivariant Gorenstein duality of
the Procesi algebra gives \(\PPB^\vee=\PPB\otimes\OO(-1)\otimes\eps\)
and \(\PPB^\eps=\OO(1)\) \cite[Prop.~3.7.4 and its proof]{Hai}.
In particular, multiplication followed by the sign projector is
a perfect pairing \(\PPB\otimes\PPB\to\OO(1)\). Under this pairing
the orthogonal of an ideal is its annihilator, since one can test
against all multiples of each of its elements. Thus the ideals of
complementary unions are orthogonal complements.

\begin{proposition}[Slater determinants]\label{prop:slater}
Let \(J=\{n-j+1,\ldots,n\}\), \(J'=J\smallsetminus\{n\}\), and
\(\mathfrak i_b=(x_b-x(p),y_b-y(p))\OO_W\). Then
\[
 \Xi_n(\PPB^{\eps_J})=
 \left(\prod_{b\in J'}\mathfrak i_b\right)^{\eps_{J'}}
 \subset(\PPB^-)^{\eps_{J'}} .
\]
\end{proposition}

\begin{proof}
The ordered point coordinates generate \(\PPB\) over \(\OO_{P_1}\).
Antisymmetrizing monomials in the slots of \(J\) writes every
\(J\)-alternant as a sum of determinants
\(\det[f_a(P_b)]_{b\in J}\) with coefficients in the other slots.
To restrict to \(W_n\), subtract \(f_a(p)\) from each of the functions
in the determinant and use multilinearity in its rows. The terms with
two constant rows vanish, and the term with all functions vanishing
at \(p\) has a zero column. The remaining terms are multiples of
determinants of \(j-1\) functions vanishing at \(p\), evaluated in the
slots \(J'\). Conversely, every such determinant is obtained by
adjoining the constant function \(1\) in the larger determinant.
These determinants span the sign part of \(\prod_{b\in J'}\mathfrak i_b\):
expand a polynomial multiple of a product of the ideal generators
as a sum of products of functions of individual slots, then apply
the sign projector.
\end{proof}

\section{The local model and the raising sequence}\label{sec:model}
Throughout this section \(m\ge1\), and \(A\), \(U\), \(\mathcal I\), \(\kappa\),
\(\alpha\) are as in Section~\ref{sec:setting}. The universal family \(U\) is
finite and flat over \(\Hilb_m\), so it is Cohen--Macaulay of codimension two
in \(A\), and \(\Hilb_{m,m+1}=\PP(\mathcal I)\), \(\Hilb_{m-1,m}=\PP(\kappa)\)
\cite{ES}.

\begin{proposition}[Local model]\label{prop:model}
Let \(u=(I,p)\) be a point of \(U\) where the socle of
\(\CC[x,y]/I\) at \(p\) has dimension \(r\). Near \(u\) there is a smooth
morphism \(M\) from \(A\) to the space of matrices with \(r+1\) rows and
\(r\) columns, with \(M(u)=0\), such that \(U\) is the locus where
\(M\) has rank less than \(r\), with the ideal generated by the maximal
minors. Étale locally, \(M\) is the projection from a product with a
smooth germ \(S\) of dimension \(2m+2-r(r+1)\). Over a
neighborhood of \(u\),
\begin{enumerate}
\item \(\Hilb_{m,m+1}=\{(a,[\lambda]):\lambda M(a)=0\}\), with
\([\lambda]\in\PP^r\). Étale locally it is the product of \(S\) and the total space
of the bundle over \(\PP^r\) of the maps
\(\varphi=M(a)\) from \(\CC^r\) to \(K_\lambda=\ker\lambda\), and the
locus where \(p\) lies in the support of \(I_m\) is the hypersurface
\(\det\varphi=0\).
\item \(\Hilb_{m-1,m}=\{(a,[\mu]):M(a)\mu=0\}\), with
\([\mu]\in\PP^{r-1}\).
\item The scheme of flags \(I_{m-1}\supset I_m\supset I_{m+1}\) whose
two quotients are supported at the same point is
\(\{(a,[\lambda],[\mu]):\lambda M(a)=0=M(a)\mu\}\), étale locally the product of
\(S\) and the total space of the vector bundle of the maps from
\(\CC^r/\mu\) to \(K_\lambda\) over \(\PP^r\times\PP^{r-1}\).
\end{enumerate}
\end{proposition}

\begin{proof}
The fiber of \(\mathcal I\) at \(u\) is \(I/\fm_pI\), of dimension
\(r+1\). As \(\OO_U\) has projective dimension two over \(\OO_A\), the
minimal resolution of \(\mathcal I\) at \(u\) is
\(0\to\OO^r\xrightarrow{M}\OO^{r+1}\to\mathcal I\to0\), with \(M(u)=0\),
and \(\mathcal I\) is generated by the maximal minors of \(M\) by the
theorem of Hilbert and Burch. Let \(M_0\) be the restriction of \(M\) to
\(\{I\}\times\CC^2\); it is a minimal resolution of \(I\) at \(p\),
because \(\OO_U\) is flat over \(\Hilb_m\). For a constant matrix \(C\)
the Hilbert--Burch complex of \(M_0+\eps C\) over \(\CC[\eps]/(\eps^2)\)
reduces to the resolution of \(\CC[x,y]/I\) at \(p\), so the local
criterion for flatness gives a flat deformation there. Keeping the
other support components fixed gives a tangent vector \(v_C\) of
\(\Hilb_m\) at \(I\). The two free resolutions of the deformed ideal,
one from \(M\) and the other from \(M_0+\eps C\), can be compared by a
chain map lifting the identity of the ideal. Its reduction is
homotopic to the identity on the special-fiber resolution. Subtracting
a lift of this homotopy makes the comparison the identity modulo
\(\eps\), hence an isomorphism. Evaluating the comparison at \(p\),
where \(M_0\) vanishes, gives \(dM_u(v_C)=C\). Thus \(M\) is smooth
at \(u\). The symmetric
algebra of \(\mathcal I\) is the quotient of \(\OO[\lambda_0,\dots,
\lambda_r]\) by the entries of \(\lambda M\), which gives (1); the ideal
of the locus in (1) is generated by the maximal minors of \(M\), which
on \(\lambda M=0\) are multiples of \(\det\varphi\) by the coordinates
of \(\lambda\). The sheaf \(\kappa\) is the cokernel of the transpose of
\(M\), which gives (2). The scheme of flags is the fiber product of the
two over \(A\), which gives (3).
\end{proof}

For \(m=n-1\) and \(p\in D\) the scheme in (1) is \(P_1=\PFH_{n,n-1}\), with the
divisor \(E\), and the scheme in (2) is \(\PFH_{n-1,n-2}\). Let \(\cT\) be the
scheme of flags \(I_{n-2}\supset I_{n-1}\supset I_n\) whose two quotients are
supported at the same point \(p\) of \(D\). The models above restrict to this
slice by translating the \(y\)-coordinate of the mark to zero. Let
\(g\colon\cT\to E\) and \(h\colon\cT\to\PFH_{n-1,n-2}\) forget \(I_{n-2}\) and
\(I_n\), that is, \(\mu\) and \(\lambda\). Let \(\pi\colon P_1\to A\) send
\((I_{n-1}\supset I_n)\) to \((I_{n-1},p)\). The scheme-theoretic preimage
\(\pi^{-1}(U)\) is \(E\). Indeed, the ideal of \(U\) is generated by the values
\(f(p)\) of the local sections \(f\) of the universal ideal, so the ideal of
\(\pi^{-1}(U)\) is the image of evaluation at \(p\) on \(I_{n-1}\); this evaluation
factors through the surjection \(I_{n-1}\to\LL_1\) as \(s\), whose image is the
ideal of \(E\). Let \(\beta=\pi|_E\colon E\to U\). Then \(\cT=E\times_U\PFH_{n-1,n-2}\),
and \(g\) is the base change of \(\alpha\) under \(\beta\). Let
\(\WW^-_E=\WW^-/s\WW^-\), the restriction of
\(\WW^-\) to \(E\). On \(\cT\) the mark of the pair \(I_{n-2}\supset I_{n-1}\) is
\(p\), and \(g^*\WW^-_E\) is the pullback under \(h\) of the bundle of
colorings of \(\PFH_{n-1,n-2}\). We write \(\MM_{(n-1)}\), \(\WW_{(n-1)}\) for the
sheaves \(\MM\), \(\WW\) of \(\PFH_{n-1,n-2}\). For \(i\le n-1\) let
\(C_i\subset W\) be the reduced locus where the \(i\)-th ordered point of
\(I_{n-1}\) equals \(p\). Every component of \(C_i\) dominates \(E\), as
in Proposition~\ref{prop:modification}.

\begin{corollary}\label{cor:model}
For \(n\ge2\):
\begin{enumerate}
\item \(\cT\) is smooth and irreducible of dimension \(2n-2\).
\item Étale locally over \(u\) the divisor \(E\) is the product of a
smooth germ and the hypersurface \(\det\varphi=0\) in the square
matrices of size \(r\), and \(g\) is its resolution by the pairs
\((\varphi,[\mu])\) with \(\varphi\mu=0\).
\item Let \(\Phi\cong\PP^{r-1}\) be a fiber of \(g\). Its normal bundle
in \(\cT\) is the sum of a trivial bundle and of \(r\) copies of
\(\Omega_\Phi(1)\), and \(\omega_\cT|_\Phi\) is trivial.
\item At a fixed flag \((\nu-c\subset\nu\subset\tau)\) the cokernel of
the differential of \(\cT\xrightarrow{g} E\hookrightarrow P_1\)
has the weights \(\omega_{x'}/(qt\omega_c)\)
for the addable boxes \(x'\ne b\) of \(\nu\), and its kernel has the
weights \(\omega_{c'}/\omega_c\) for the corners \(c'\ne c\). So the
Lefschetz weight is the coefficient \(\zeta_{b,c}\) of the raising formula
Lemma~\ref{lem:raising-id}.
\end{enumerate}
\end{corollary}

\begin{proof}
(2) and smoothness follow from Proposition~\ref{prop:model}. In the
incidence model the locus where \(\varphi\) has rank \(r-1\) is dense.
Over it \(g\) is an isomorphism, so \(\cT\) is irreducible and has
the dimension of \(E\). (3) The normal bundle is the sum of the tangent spaces of
\(\PP^r\) and of \(S\) and of the bundle of the maps from
\(Q=\CC^r\otimes\OO/\OO(-1)\) to \(K_\lambda\), and
\(Q^\vee=\Omega(1)\) has determinant \(\OO(-1)\); so the determinant of
the conormal bundle is \(\OO(r)\), the inverse of \(\omega_\Phi\). (4)
At a fixed point \(M\) can be chosen equivariant. Its rows correspond to
the minimal generators of \(I_\nu\), which are the monomials of the
addable boxes, and its columns to the syzygies, whose weights are those
of the monomials \(qt\,\omega_c\). So the coordinate \(M_{x'c}\) has
weight \(qt\,\omega_c/\omega_{x'}\). At the flag, \(\lambda\) is the
coordinate of the generator \(b\) and \(\mu\) is the syzygy of \(c\);
the cokernel of the differential to \(P_1\) is the space of maps from
\(\mu\) to \(K_\lambda\), and its kernel is the tangent space of \(\Phi\).
Taking the ratio of the exterior classes of the duals gives
\[
 \zeta_{b,c}=
 \frac{\prod_{x'\ne b}(1-qt\omega_c/\omega_{x'})}
      {\prod_{c'\ne c}(1-\omega_c/\omega_{c'})}.
\]
\end{proof}

For the running example \(\Lambda=((2,1)\subset(2,2))\), the socle of
\(\CC[x,y]/I_\nu\) is spanned by the classes of \(x\) and \(y\). Thus the
line \(\langle\alpha x+\beta y\rangle\) gives the point of the fiber
with smaller ideal \(I_2=I_\nu+(\alpha x+\beta y)\). In the transverse
determinantal model, a rank-one matrix \(\varphi\) has a unique kernel
line, and the zero matrix over \(\Lambda\) has every line as a choice.
The two coordinate lines give the fixed flags in Figure~\ref{fig:two-corner}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,
  box/.style={line width=.5pt},
  addable/.style={box,densely dashed,draw=black!65},
  marked/.style={draw=blue!55!black,fill=blue!8,line width=.95pt},
  subtitle/.style={font=\small\bfseries},
  detail/.style={font=\small}
]
  \node[subtitle] at (1.3,2.6) {(a) The marked diagram};
  \begin{scope}[shift={(.15,1.78)},x=.74cm,y=.74cm]
    \draw[addable] (2,0) rectangle (3,-1) node[midway] {$q^2$};
    \draw[addable] (0,-2) rectangle (1,-3) node[midway] {$t^2$};
    \draw[marked] (1,-1) rectangle (2,-2) node[midway] {$qt$};
    \draw[box] (0,0) rectangle (1,-1) node[midway] {$1$};
    \draw[box] (1,0) rectangle (2,-1) node[midway] {$q$};
    \draw[box] (0,-1) rectangle (1,-2) node[midway] {$t$};
  \end{scope}
  \node[detail] at (1.3,-.88) {$\nu=(2,1),\quad \tau=\nu+b=(2,2)$};
  \begin{scope}[xshift=4.05cm]
    \node[subtitle] at (3,2.6) {(b) The fiber over \(\Lambda=(\nu\subset\tau)\)};
    \node at (3,1.58) {$g^{-1}(\Lambda)=\PP\langle x,y\rangle\cong\PP^1$};
    \draw[black!72,line width=.65pt] (.05,.62) -- (5.95,.62);
    \fill (.95,.62) circle (2.2pt);
    \fill (5.05,.62) circle (2.2pt);
    \draw[fill=white,draw=black,line width=.65pt] (3,.62) circle (2.4pt);
    \node at (.95,.2) {$[1:0]$};
    \node at (3,.2) {$[\alpha:\beta]$};
    \node at (5.05,.2) {$[0:1]$};
    \node[detail] at (.95,-.26) {$\langle x\rangle$};
    \node[detail] at (3,-.26) {$\langle\alpha x+\beta y\rangle$};
    \node[detail] at (5.05,-.26) {$\langle y\rangle$};
    \node[detail] at (.95,-.88) {$((1,1)\subset\nu\subset\tau)$};
    \node[detail] at (5.05,-.88) {$((2)\subset\nu\subset\tau)$};
  \end{scope}
\end{tikzpicture}
\caption{The shaded box \(b\) has weight \(qt\), and the dashed boxes are
the other addable boxes of \(\nu\). The solid points in (b) are the two
torus-fixed flags, corresponding to removal of the boxes of weights
\(q\) and \(t\).}
\label{fig:two-corner}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=stealth,scale=.85]
  \begin{scope}
    \draw (-1.2,1.5) -- (-1.2,-1.5); \draw (1.2,1.5) -- (1.2,-1.5);
    \draw (0,1.5) ellipse (1.2 and 0.32);
    \draw (-1.2,-1.5) arc (180:360:1.2 and 0.32);
    \draw[dashed,black!50] (1.2,-1.5) arc (0:180:1.2 and 0.32);
    \draw[very thick,blue!60!black] (-1.2,0) arc (180:360:1.2 and 0.32);
    \draw[very thick,dashed,blue!40] (1.2,0) arc (0:180:1.2 and 0.32);
    \fill (-0.75,-0.25) circle (1.8pt); \fill (0.75,-0.25) circle (1.8pt);
    \node[blue!60!black,left] at (-1.25,0) {\(\Phi=g^{-1}(\Lambda)\cong\PP^1\)};
    \node at (0,-2.3) {\(\cT=\{(\varphi,[\mu]):\varphi\mu=0\}\)};
  \end{scope}
  \draw[->] (3.9,0) -- node[above]{\(g\)} (5.4,0);
  \begin{scope}[xshift=7.6cm]
    \draw (0,1.5) ellipse (1.2 and 0.32);
    \draw (-1.2,1.5) -- (1.2,-1.5); \draw (1.2,1.5) -- (-1.2,-1.5);
    \draw (-1.2,-1.5) arc (180:360:1.2 and 0.32);
    \draw[dashed,black!50] (1.2,-1.5) arc (0:180:1.2 and 0.32);
    \fill[blue!60!black] (0,0) circle (2.4pt);
    \node[right] at (0.25,0) {\(\varphi=0\)};
    \node at (0,-2.3) {\(E=\{\det\varphi=0\}\)};
  \end{scope}
\end{tikzpicture}
\caption{The local model of Corollary~\ref{cor:model}(2) for \(r=2\), with the
smooth factor omitted (schematic). The divisor \(E\) is the cone of singular
\(2\times2\) matrices, and \(\cT\) records a kernel line \([\mu]\). Over a matrix of
rank one the kernel line is unique, so \(g\) is an isomorphism there; over
\(\varphi=0\) every line occurs. In the running example this fiber is the line
of Figure~\ref{fig:two-corner}(b), with its two fixed points.}
\label{fig:local-model}
\end{figure}

\begin{theorem}[Raising sequence]\label{thm:raise}
\begin{enumerate}
\item The map \(g\colon\cT\to E\) is proper birational with
\(g_*\OO_\cT=\OO_E\).
\item Let \(\mathcal S\subset g^*\WW^-_E\) be the sheaf on \(\cT\)
of the colorings whose color at the mark lies in \(\ell\) at the
generic point. Then there is an exact sequence
\[
 0\to\LL_1\otimes\WW^-\xrightarrow{\ s\ }\MM'\to g_*\mathcal S\to0 .
\]
\item If (A) holds for \(\PFH_{n-1,n-2}\), then
\(\mathcal S=h^*\MM_{(n-1)}\) is a subbundle, with \(\MM_{(n-1)}\)
the sheaf of marked colorings at level \(n-1\).

\end{enumerate}
\end{theorem}

\begin{proof}
(1) In the incidence model of Corollary~\ref{cor:model}, \(g\) is
projective and is an isomorphism over matrices of rank \(r-1\). The
determinantal hypersurface is Cohen--Macaulay, and the locus of
matrices of rank at most \(r-2\) has codimension three in it when
\(r\ge2\). Thus \(E\) is normal by Serre's criterion, and proper
birationality gives \(g_*\OO_\cT=\OO_E\).

(2) By Proposition~\ref{prop:modification}, \(\MM'\) consists of the sections of
\(\WW^-\) whose restriction to \(C_i\) has its \(i\)-th color in
\(\ell\), for all \(i\). This condition depends only on the image in
\(\WW^-_E\), and \(s\WW^-\subset\MM'\). So \(\MM'/s\WW^-\) is the
sheaf \(\mathcal Q\) of the sections of \(\WW^-_E\) that satisfy the
condition on every \(C_i\). Since \(C_i\) is reduced and all its
components dominate \(E\), the condition holds if and only if it holds at the
generic point of \(E\). By (1) and the projection formula,
\(g_*g^*\WW^-_E=\WW^-_E\), and \(g_*\mathcal S\) consists of the
sections of \(\WW^-_E\) that satisfy the condition at the generic
point. So \(g_*\mathcal S=\mathcal Q\).

(3) A subbundle is saturated, and at the generic point of \(\cT\) the
fiber of \(h^*\MM_{(n-1)}\) is the space of the colorings with the
color of \(p\) in \(\ell\).

\end{proof}

\section{The splitting on the fibers}\label{sec:split}
Guo, Kang, Su and Xiong have proved that the pullback of the Procesi bundle of
\(\Hilb_{m-1}\) to a neighborhood of a fiber of \(\alpha\colon\Hilb_{m-1,m}\to
U\) is a direct sum of exterior powers of the tautological quotient bundle of
the fiber \cite[Thm.~B]{GKSX}. We use the same exterior powers in the
local models for \(\alpha\) and \(g\).

Throughout, \(m\ge1\), \(u=(I,p)\in U\) is a point at which the socle of
\(\CC[x,y]/I\) at \(p\) has dimension \(r\ge1\), and \(\Phi=\alpha^{-1}(u)\cong
\PP^{r-1}\). Let \(\Theta=T_\Phi(-1)\), of rank \(r-1\) and determinant
\(\OO(1)\), so that \(0\to\OO(-1)\to\CC^r\otimes\OO\to\Theta\to0\) and
\((\Lambda^a\Theta)^\vee\cong\Lambda^{r-1-a}\Theta(-1)\), and let
\(\mathfrak T=\bigoplus_{a=0}^{r-1}\Lambda^a\Theta\). By
Proposition~\ref{prop:model}(2), \(\Hilb_{m-1,m}\) has an incidence
presentation over a neighborhood \(U_0\) of \(u\). It is étale locally
the product of a smooth germ and the total space of
\(\Hom(\Theta,\OO^{r+1})\) over \(\PP^{r-1}\). Let
\(\varpi\colon\alpha^{-1}(U_0)\to\Phi\) be the incidence projection and
\(\tilde\Theta=\varpi^*\Theta\); near \(\Phi\) we also write \(\mathfrak T\) for
\(\bigoplus_a\Lambda^a\tilde\Theta\). The conormal bundle of \(\Phi\) is
the sum of a trivial bundle and \(\Theta\otimes(\CC^{r+1})^\vee\), so its symmetric powers are
sums of Schur functors \(\mathbb S_\lambda\Theta\).

The same holds for \(g\colon\cT\to E\) near a fiber \(\Phi=g^{-1}(x)\), \(x\in
E\) over \(u\), with \(m=n-1\): by Proposition~\ref{prop:model}(3) and
Corollary~\ref{cor:model}, \(\cT\) is étale locally the product of a smooth germ
and the total space of the bundle \(\Hom(\CC^r/\mu,K_\lambda)\) over \(\Phi\),
whose conormal bundle is the sum of a trivial bundle and \(\Theta^{\oplus r}\), and \(\Phi\) is the
scheme-theoretic fiber; we write \(\varpi\) for the
projection and \(\tilde\Theta=\varpi^*\Theta\), which is also \(h^*\tilde\Theta\).
We call these the two \emph{local models}. The proofs below use only that
\(\Phi\) is the scheme-theoretic fiber over a point and that its conormal bundle
is a sum of trivial bundles and copies of \(\Theta\); so they apply to both.

We use repeatedly that \(\Theta\) is \(0\)-regular, that tensor products of
\(0\)-regular bundles are \(0\)-regular \cite[Prop.~1.8.9]{Laz}, so that the
\(\Lambda^a\Theta\otimes\mathbb S_\lambda\Theta\) are \(0\)-regular, and that a
\(0\)-regular bundle \(F\) satisfies \(H^i(F(t))=0\) for \(i>0\) and \(t\ge-i\), in
particular \(H^i(F)=H^i(F(-1))=0\) for \(i>0\). Finally, the bundles
\(\Lambda^a\Theta\cong(\Omega^a(a))^\vee\), \(0\le a\le r-1\), form Beilinson's
strong exceptional collection: \(\operatorname{End}(\Lambda^a\Theta)=\CC\),
\(\Hom(\Lambda^b\Theta,\Lambda^a\Theta)=0\) for \(b>a\), and
\(\operatorname{Ext}^{i}(\Lambda^a\Theta,\Lambda^b\Theta)=0\) for \(i>0\). Indeed
\(\Hom(\Lambda^b\Theta,\Lambda^a\Theta)=H^0(\Lambda^a\Theta\otimes
\Lambda^{r-1-b}\Theta(-1))\); the summands of \(\Lambda^a\Theta\otimes
\Lambda^{r-1-b}\Theta\) are Schur functors \(\mathbb S_\lambda\Theta\) with
\(|\lambda|=a+r-1-b\), and \(\mathbb S_\lambda\Theta\otimes\det\Theta^{-1}\) has no
sections by Borel--Weil when \(\lambda\) has fewer than \(r-1\) rows, which is
the case if \(b>a\); if \(b=a\) only \(\lambda=(1^{r-1})\) contributes, once. The
higher groups are \(H^i(F(-1))\) with \(F\) \(0\)-regular. In particular
\(\operatorname{add}(\mathfrak T)\) and \(\operatorname{add}(\mathfrak T^\vee)\)
are closed under extensions on \(\Phi\), and the Krull--Schmidt theorem holds
in them.

\begin{lemma}[Rigidity]\label{lem:rigid}
\begin{enumerate}
\item \(R^i\alpha_*(\Lambda^a\tilde\Theta\otimes\mathbb
S_\lambda\tilde\Theta)=0\) and \(R^i\alpha_*(\Lambda^a\tilde\Theta\otimes
\mathbb S_\lambda\tilde\Theta\otimes\varpi^*\OO(-1))=0\) near \(u\), for
\(i>0\), all \(a\) and all \(\lambda\).
\item Let \(F\) be a vector bundle on \(\alpha^{-1}(U_0)\) such that
\(F|_\Phi\cong\bigoplus_a(\Lambda^a\Theta)^{e_a}\). Then
\(F\cong\bigoplus_a(\Lambda^a\tilde\Theta)^{e_a}\) over \(\alpha^{-1}(W')\)
for a neighborhood \(W'\subset U_0\) of \(u\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since \(\Phi\) is the scheme-theoretic fiber, the theorem on formal functions
\cite[Thm.~III.11.1]{Har} reduces the
statement to \(H^i(\Phi,G\otimes\operatorname{Sym}^k(N^\vee))=0\) for
\(i>0\), where \(N\) is the normal bundle of \(\Phi\) and \(G\) is
\(\Lambda^a\Theta\otimes\mathbb S_\lambda\Theta\) or its twist by \(\OO(-1)\); this
holds because \(G\otimes\operatorname{Sym}^k(N^\vee)\) is a sum of \(0\)-regular bundles
or of their twists by \(\OO(-1)\).
(2) Let \(\mathfrak F=\bigoplus_a(\Lambda^a\tilde\Theta)^{e_a}\) and let
\(\Phi_k\) be the subscheme defined by the \((k+1)\)-st power of the
ideal of \(\Phi\). An isomorphism \(F|_{\Phi_k}\to\mathfrak F|_{\Phi_k}\)
lifts to \(\Phi_{k+1}\) if
\(H^1(\Phi,\mathcal End(\mathfrak F|_\Phi)\otimes\operatorname{Sym}^{k+1}
(N^\vee))=0\), and every lift of an isomorphism is an isomorphism. The
bundle \(\mathcal End(\mathfrak F|_\Phi)\) is a sum of bundles
\(\Lambda^b\Theta\otimes\Lambda^{r-1-a}\Theta(-1)\), so the obstruction
groups are of the form \(H^1(G(-1))\) with \(G\) \(0\)-regular, and they
vanish. So there are compatible isomorphisms on all \(\Phi_k\). By the
theorem on formal functions they define an element \(\hat\psi\) of the
completion at \(u\) of the finitely generated module
\(H=\alpha_*\mathcal Hom(F,\mathfrak F)\). Choose \(\psi\in H_u\) with
\(\psi-\hat\psi\in\fm_u\hat H_u\). Then \(\psi\) and \(\hat\psi\) agree on
\(\Phi\), so \(\psi\) is an isomorphism along \(\Phi\), hence on
\(\alpha^{-1}(W')\) for some \(W'\), because \(\alpha\) is proper.
\end{proof}

\begin{remark}\label{rem:rigidT}
The proof of Lemma~\ref{lem:rigid} uses only that the ambient scheme is smooth along
\(\Phi\), so that the conormal sheaves \(I^k/I^{k+1}\) of \(\Phi\) are the symmetric
powers of its conormal bundle, that \(\Phi\) is the scheme-theoretic fiber over a point,
and that these symmetric powers are sums of bundles \(\mathbb S_\lambda\Theta\). For
\(\cT\) the smoothness is Corollary~\ref{cor:model}(1). So it applies in the local model of \(g\) as well: near
\(\Phi=g^{-1}(x)\), with \(\tilde\Theta\) and \(\varpi\) as above. The same holds for
Lemma~\ref{lem:Tvanish} below.
\end{remark}

\begin{proposition}[Determinantal modules]\label{thm:split}
In the coordinates of Proposition~\ref{prop:model}, where
\(M\) is the \((r+1)\times r\) matrix whose maximal minors define \(U\)
in \(A\), we have \(R^{>0}\alpha_*\Lambda^a\tilde\Theta=0\), and
\(M_a:=\alpha_*\Lambda^a\tilde\Theta\) is the cokernel of
\[
 \Lambda^{r-a}M^{T}\colon\ \Lambda^{r-a}(\CC^{r+1})^\vee\otimes\OO_A
 \longrightarrow\Lambda^{r-a}(\CC^r)^\vee\otimes\OO_A
 \cong\Lambda^a\CC^r\otimes(\det\CC^r)^{-1}\otimes\OO_A .
\]
It is a maximal Cohen--Macaulay \(\OO_U\)-module of rank \(\binom{r-1}a\),
minimally generated by \(\binom ra\) elements, with a free resolution
\(0\to\OO_A^{\binom r{a+1}}\to\OO_A^{\binom{r+1}{a+1}}\to\OO_A^{\binom ra}\to M_a\to0\);
\(M_0=\OO_U\) and \(M_{r-1}=\kappa\).
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:model}(2), near \(u\) the morphism \(\alpha\) is the base
change, along the smooth morphism \(M\), of the resolution
\(Z=\{(\phi,[\mu]):\phi\mu=0\}\to\{\operatorname{rk}\phi<r\}\) of the variety of
\((r+1)\times r\) matrices of non-maximal rank, and \(\tilde\Theta\) is pulled back
from \(\PP^{r-1}\). This is the setting of \cite{BLV} for the generic map
\(\phi^T\) from a free module of rank \(r+1\) to one of rank \(r\), and
\(\Lambda^a\Theta\cong\Omega^{r-1-a}(r-a)\) on \(\PP^{r-1}\). By
\cite[Thm.~5.1]{BLV} with \(c=0\) and \cite[Example~5.3]{BLV}, the higher direct
images of these bundles vanish, and by \cite[Thm.~6.1]{BLV} the direct image of
\(\Omega^{r-1-a}(r-a)\) is the cokernel of \(\Lambda^{r-a}\phi^T\). Both statements
are compatible with flat base change. The cokernel of \(\Lambda^{r-a}\phi^T\) is a
maximal Cohen--Macaulay module over the determinantal ring \cite[\S1]{BLV}. Its rank
is that of \(\Lambda^a\Theta\), and its projective dimension over \(\OO_A\) is two,
the codimension of \(U\). The presentation has entries in the maximal ideal of
\(u\), which gives the number of generators and, by a rank count, the shape of the
resolution. For \(a=0\) and \(a=r-1\) the cokernels of \(\Lambda^rM^T\) and \(M^T\)
are \(\OO_U\) and \(\kappa\) (Proposition~\ref{prop:model}).
\end{proof}

The modules \(M_a\) pull back to the determinantal modules of the square matrix
\(\varphi\) of Corollary~\ref{cor:model}(2).

\begin{lemma}\label{lem:det}
Let \(n\ge2\), \(m=n-1\), and let \(\pi\colon P_1\to A\) be as in
Section~\ref{sec:model}, so that \(\beta=\pi|_E\). Near a
point of \(E\) over \(u\in U\), where the socle has dimension \(r\):
\begin{enumerate}
\item \(\pi^*M_a\cong\operatorname{coker}(\Lambda^{r-a}\varphi^T)\), a maximal
Cohen--Macaulay \(\OO_E\)-module;
\item \(R^ig_*\Lambda^a\tilde\Theta=0\) for \(i>0\), and
\(g_*\Lambda^a\tilde\Theta\cong\pi^*M_a\) is generated by the image of
\(H^0(\Phi,\Lambda^a\Theta)=\Lambda^a\CC^r\). In particular \(g_*\OO_\cT=\OO_E\)
and \(R^ig_*\OO_\cT=0\) for \(i>0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Proposition~\ref{prop:model}(1) the pullback of \(M\) to \(P_1\) factors as
\(\iota_\lambda\circ\varphi\), where \(\iota_\lambda\colon K_\lambda\to\CC^{r+1}\) is the
inclusion of a subbundle of rank \(r\). Hence \(\pi^*\Lambda^{r-a}M^T=
\Lambda^{r-a}\varphi^T\circ\Lambda^{r-a}\iota_\lambda^T\), and
\(\Lambda^{r-a}\iota_\lambda^T\) is surjective; so
\(\pi^*M_a=\operatorname{coker}(\Lambda^{r-a}\varphi^T)\) by
Proposition~\ref{thm:split}. The determinant of \(\Lambda^{r-a}\varphi\) is
\((\det\varphi)^{\binom{r-1}a}\), which is not a zero divisor, so \(\pi^*M_a\) has
projective dimension one on the smooth variety \(P_1\) and is maximal
Cohen--Macaulay on the divisor \(E\).

(2) By Corollary~\ref{cor:model}(2), \(g\) is étale locally the product of a
smooth germ with the resolution \(\{(\varphi,[\mu]):\varphi\mu=0\}\to\{\det\varphi=0\}\)
of the generic square determinantal hypersurface of size \(r\), and
\(\Lambda^a\tilde\Theta\) is pulled back from \(\Lambda^a\Theta\cong
\Omega^{r-1-a}(r-a)\) on \(\Phi\). So \cite[Thms.~5.1 and~6.1]{BLV}, applied to
square matrices, give \(R^{>0}g_*\Lambda^a\tilde\Theta=0\) and an isomorphism
\(g_*\Lambda^a\tilde\Theta\cong\operatorname{coker}(\Lambda^{r-a}\varphi^T)\),
compatible with the surjections from \(\Lambda^a\CC^r=H^0(\Phi,\Lambda^a\Theta)\).
By (1) this is \(\pi^*M_a\). For \(a=0\), \(M_0=\OO_U\).
\end{proof}

\section{Polygraphs with a moving avoided point}\label{sec:avoid}
The direct image theorems below need the freeness of certain polygraphs over
\(\CC[\mathbf y]\). They follow from a step of Haiman's proof of the polygraph theorem.
On its way from the polygraph \(Z(n,l-1)\) to \(Z(n,l)\), Haiman's induction passes
through the \emph{special arrangements} of \cite[\S4.9]{Hai}, in which one further point
lies on a coordinate line and avoids the further points before it, and it proves that
their coordinate rings are free over \(\CC[\mathbf y]\). Up to a translation these are
the arrangements we need.

\subsection{Special arrangements}
Let \(m,l\ge1\). On \((\CC^2)^m\times(\CC^2)^l\) we use the coordinates
\(x_i,y_i\) of the points \(P_i\) and \(u_k,v_k\) of the points \(Q_k\). For
\(f\colon[l]\to[m]\) let \(W_f=\{Q_k=P_{f(k)}\ \text{for all}\ k\}\) be the
graph of \(f\). The polygraph is \(Z(m,l)=\bigcup_fW_f\). For
\(r\in[m]\) and \(k\in[l]\), the special arrangement of
\cite[Def.~4.9.1]{Hai} is the reduced union
\[
 Z'(r,k)=\bigcup\big\{\{u_k=0\}\cap W_f:\ f(k)\in[r]\smallsetminus
 f([k-1])\big\}.
\]
So on \(Z'(r,k)\) the point \(Q_k\) is one of \(P_1,\dots,P_r\) and lies
on the line \(u=0\), the points \(Q_1,\dots,Q_{k-1}\) are different
from \(Q_k\), and \(Q_{k+1},\dots,Q_l\) are arbitrary points among the
\(P_i\).

\begin{theorem}[Haiman]\label{thm:special}
For all \(m\), \(l\), \(r\in[m]\) and \(k\in[l]\), the coordinate ring of
\(Z'(r,k)\) is a free \(\CC[\mathbf y]\)-module.
\end{theorem}

\begin{proof}
Apply \cite[Lemma~4.9.6]{Hai} to the common basis of the polygraph
\(Z(m,l-1)\) supplied by \cite[Thm.~4.2]{Hai}.
\end{proof}

\subsection{Polygraphs with an avoided moving point}
\begin{definition}\label{def:avoid}
For \(C\subset[m]\) and \(1\le k\le l\) let
\(L_m(C;k,l)\subset(\CC^2)^m\times(\CC^2)^l\) be the reduced union of the
graphs \(W_f\) of the maps \(f\colon[l]\to[m]\) such that
\[
 f(k)\in C\qquad\text{and}\qquad f(k)\notin f([k-1]).
\]
\end{definition}

So \(Q_k\) is one of the \(P_i\) with \(i\in C\), the points
\(Q_1,\dots,Q_{k-1}\) avoid \(Q_k\), and \(Q_{k+1},\dots,Q_l\) are
unrestricted. As in Section~\ref{sec:setting}, \(\mathcal J\subset\CC[\mathbf
x,\mathbf y]\) is the ideal of the diagonals of \(P_1,\dots,P_m\). It is
generated by the space \(A\) of alternating polynomials
\cite[Cor.~3.8.3]{Hai}. For a ring \(R\) over \(\CC[\mathbf x,\mathbf y]\),
\(\mathcal J^dR\) denotes the ideal that \(\mathcal J^d\) generates in \(R\).

\begin{theorem}\label{thm:avoid}
For all \(m\ge1\), \(C\subset[m]\), \(1\le k\le l\) and \(d\ge0\), the
module \(\mathcal J^d\,\CC[L_m(C;k,l)]\) is free over \(\CC[\mathbf y]\).
\end{theorem}

\begin{proof}
\emph{Step 1: \(d=0\).} A permutation \(\sigma\) of the points
\(P_1,\dots,P_m\) maps \(L_m(C;k,l)\) to \(L_m(\sigma(C);k,l)\), and it acts
on \(\CC[\mathbf y]\) by an automorphism. So we may assume that \(C=[r]\).
If \(r=0\) the arrangement is empty. Write \(L=L_m([r];k,l)\). For
\(t\in\CC\) let \(\tau_t\) be the translation that adds \(t\) to all the
coordinates \(x_i\) and \(u_j\) and fixes all \(y_i\) and \(v_j\). Every
\(W_f\) is stable under \(\tau_t\), hence so is \(L\). Let \(L'\subset L\)
be the closed subscheme defined by \(u_k=0\). The morphisms
\[
 L'\times\mathbb A^1\to L,\ (p,t)\mapsto\tau_t(p),\qquad
 L\to L'\times\mathbb A^1,\ p\mapsto\big(\tau_{-u_k(p)}(p),u_k(p)\big)
\]
are inverse to each other. Hence \(\CC[L]\cong\CC[L']\otimes\CC[t]\) as
\(\CC[\mathbf y]\)-modules. Since \(L\) is reduced, so is \(L'\). As a
set, \(L'\) is the union of the \(\{u_k=0\}\cap W_f\) with \(f(k)\in
[r]\smallsetminus f([k-1])\), which is \(Z'(r,k)\). So \(\CC[L']\) is the
coordinate ring of \(Z'(r,k)\), which is free by
Theorem~\ref{thm:special}, and therefore \(\CC[L]\) is free.

\emph{Step 2: \(d\ge1\).} We use the antisymmetrization of
\cite[proof of Prop.~3.8.1]{Hai} and \cite[Prop.~3.4]{GKSX}. Let
\(l'=l+md\) and \(L^+=L_m([r];k,l')\). Its further points
\(Q_{l+1},\dots,Q_{l'}\) are unrestricted, because the condition in
Definition~\ref{def:avoid} involves only the values of \(f\) on \([k]\).
Group these further points into \(d\) consecutive blocks of \(m\). Let
\(G=\fS_m^d\) permute the points within each block, and let \(e\in\CC[G]\)
be the idempotent of the sign character. Then \(G\) preserves \(L^+\) and
acts on \(\CC[L^+]\) by \(\CC[\mathbf x,\mathbf y]\)-algebra automorphisms.
Let \(\varepsilon\colon L\to L^+\) be the morphism that sets the \(i\)-th
point of every block equal to \(P_i\). We claim that \(\varepsilon^*\)
maps \(e\,\CC[L^+]\) isomorphically onto \(\mathcal J^d\,\CC[L]\).

\emph{The image.} The polynomial ring of \((\CC^2)^{m+l'}\) is
\(\CC[\mathbf x,\mathbf y,u_{\le l},v_{\le l}]\otimes\CC[(\CC^2)^{md}]\),
and \(e\) maps it onto \(\CC[\mathbf x,\mathbf y,u_{\le l},v_{\le l}]\otimes
A^{\otimes d}\), where \(A\) is the space of alternating polynomials in
the points of one block. The surjection onto \(\CC[L^+]\) is
\(G\)-equivariant, so \(e\,\CC[L^+]\) is the image of this subspace. Now
\(\varepsilon^*\) maps \(h\otimes g_1\otimes\dots\otimes g_d\) to
\(h\,g_1(P)\cdots g_d(P)\). Hence \(\varepsilon^*(e\,\CC[L^+])=A^d\,\CC[L]
=\mathcal J^d\,\CC[L]\), because \(\mathcal J=\CC[\mathbf x,\mathbf y]A\).

\emph{Injectivity.} Let \(\varphi\in e\,\CC[L^+]\) with
\(\varepsilon^*\varphi=0\). Since \(L^+\) is the reduced union of its
graphs, it suffices to show that \(\varphi\) vanishes on each graph
\(W_f\) in \(L^+\). Suppose first that \(f\) takes the same value at two
positions of one block. The transposition \(w\in G\) of these positions
fixes \(W_f\) pointwise, and \(\varphi\circ w=-\varphi\), so
\(\varphi|_{W_f}=0\). Otherwise \(f\) is bijective on each block, and
some \(w\in G\) carries \(W_f\) onto \(W_{f'}\), where \(f'\) agrees with
\(f\) on \([l]\) and maps the \(i\)-th position of every block to \(i\).
Then \(W_{f'}=\varepsilon(W_{f|[l]})\subset\varepsilon(L)\), on which
\(\varphi\) vanishes; hence \(\varphi\) vanishes on \(W_f\) as well.

By Step 1, \(\CC[L^+]\) is free over \(\CC[\mathbf y]\). Grade all rings by
the total degree. Then \(e\,\CC[L^+]\) is a graded direct summand of a
graded free \(\CC[\mathbf y]\)-module whose grading is bounded below. So it
is graded projective, and hence free. By the claim, so is
\(\mathcal J^d\,\CC[L]\).
\end{proof}

For \(C=[m]\) and \(k=1\) the arrangement is the polygraph, and
Theorem~\ref{thm:avoid} is \cite[Prop.~3.8.1]{Hai} with further points.
For \(|C|=1\), with \(Q_k\) the last point, it is \cite[Prop.~3.4]{GKSX}.
The new cases are those with \(1<|C|<m\).

We use Theorem~\ref{thm:avoid} in the following form. For \(m\ge1\),
\(C\subset[m]\) and \(b\ge0\), let \(A_{m,C,b}\subset(\CC^2)^m\times(\CC^2)^{1+b}\)
be the reduced union of the graphs \(\{Q_k=P_{f(k)},\ 0\le k\le b\}\) of the
maps \(f\colon\{0,\dots,b\}\to[m]\) with
\[
 f(0)\in C\qquad\text{and}\qquad f(k)\ne f(0)\ \text{ for } 1\le k\le b .
\]
So the point \(Q_0\) is one of the \(P_i\) with \(i\in C\), and the points
\(Q_1,\dots,Q_b\) are among the other points.

\begin{corollary}\label{conj:moving}
For all \(m\), \(C\), \(b\) and \(d\ge0\), the module \(\mathcal J^d\,\CC[A_{m,C,b}]\) is
free over \(\CC[\mathbf y]\).
\end{corollary}

\begin{proof}
Listing the points \(Q_0,Q_1,\dots,Q_b\) in the order \(Q_1,\dots,Q_b,Q_0\)
identifies \(A_{m,C,b}\) with \(L_m(C;b+1,b+1)\). This change of coordinates
fixes the \(P_i\), so it respects \(\mathcal J\) and \(\CC[\mathbf y]\). Apply
Theorem~\ref{thm:avoid}.
\end{proof}

\section{Direct images for unions of sheets}\label{sec:direct}
Guo, Kang, Su and Xiong's splitting theorem \cite[Thm.~B]{GKSX}
uses twisted direct image computations for one sheet. We extend their
argument to the invariant and alternating parts of unions of sheets.

Let \(m\ge1\). On \(\Hilb_{m-1,m}\) let \(Z'=X_m\times_{\Hilb_m}\Hilb_{m-1,m}\),
with the sheets \(W_i=\{P_i=\text{mark}\}\) and their unions \(Y_C\),
\(C\subset[m]\). For \(b\ge0\) let \(Y_{C,b}=Y_C\times_{\Hilb_{m-1}}Z_{m-1}^{\,b}\),
where \(Z_{m-1}^{\,b}\) is the \(b\)-fold fiber product of the universal family of
\(\Hilb_{m-1}\), so that \(Q_1,\dots,Q_b\) are points of \(I_{m-1}\). Let
\(\Gamma_{C,b}\subset X_m\times_{\Hilb_m}U^{1+b}\) be the reduced union of the
graphs of the maps \(f\) of Corollary~\ref{conj:moving}, with \(Q_0\) the point
of the first factor \(U\), and let \(g_{C,b}\colon Y_{C,b}\to\Gamma_{C,b}\) be the
map induced by \(\alpha\), with \(Q_0\) the mark. As in \cite[Prop.~3.2]{GKSX},
whose proof applies verbatim, \(X_m\times_{\Hilb_m}U^{1+b}\) is the \(\operatorname{Proj}\)
of \(\bigoplus_d\mathcal J^d\,\CC[Z(m,1+b)]\), with \(Z(m,1+b)\) the polygraph, and its
reduced closed subscheme \(\Gamma_{C,b}\) is
\(\operatorname{Proj}\bigoplus_d\mathcal J^d\CC[A_{m,C,b}]\): both are reduced, and they
agree on the locus where the \(y_i\) are distinct. By
Corollary~\ref{conj:moving}, \(\OO_{\Gamma_{C,b}}\) is flat over
\(\CC[\mathbf y]\), as in \cite[Cor.~3.6]{GKSX}.

For \(C\subset[m]\) write \(C^c=[m]\smallsetminus C\), let \(\fS_{C^c}\) permute the
positions in \(C^c\), with sign character \(\eps_{C^c}\), and put
\(\overline Y_{C,b}=Y_{C,b}/\fS_{C^c}\), \(\overline\Gamma_{C,b}=\Gamma_{C,b}/\fS_{C^c}\),
\(\overline Y_C=\overline Y_{C,0}\). For nonempty \(K\subset[m]\) let
\[
 \mathcal A_K=\Xi_k(\PPB^{\eps_K})\;\cong\;\OO_{Y_K}^{\eps_K}\qquad(k\in K),
\]
the alternating functions on \(Y_K\); an alternating function on \(Y_K\) is
determined by its restriction to one sheet \(W_k\), \(k\in K\). For \(K=[m]\),
\(\mathcal A_{[m]}=\PPB^\eps\cong\OO(1)\) is pulled back from \(\Hilb_m\). As sheaves on
\(\Hilb_{m-1,m}\), \(\OO_{\overline Y_{C,b}}=\OO_{\overline Y_C}\otimes \mathsf q^*\BB^{\otimes b}\)
and \((\OO_{Y_{K,b}})^{\eps_K}=\mathcal A_K\otimes \mathsf q^*\BB^{\otimes b}\), where
\(\BB=\BB_{m-1}\).

\begin{lemma}\label{lem:Adual}
Let \(K\subset[m]\) be nonempty and \(C=K^c\). Then
\(\MM_{|K|}\cong(\fa^{(C)})^{\fS_K}\), and (A) holds in weight \(|K|\) near a
point if and only if \(\mathcal A_K\) is locally free there. Moreover
\(\mathcal A_K^\vee\cong\MM_{|K|}(-1)\) and \(\OO_{\overline Y_C}^\vee\cong
(\fa^{(K)})^{\eps_K}(-1)\).
\end{lemma}

\begin{proof}
The first statement is the definition after relabeling. The perfect
pairing of Section~\ref{sec:link} restricts to a perfect pairing
\(\PPB^{\fS_K}\otimes\PPB^{\eps_K}\to\OO(1)\), under which
\((\fa^{(C)})^{\fS_K}\) and \((\fa^{(K)})^{\eps_K}\) are each other's orthogonals,
by the annihilator identity and exactness of the character projectors.
One is a subbundle exactly when the other is. Finally
\(\PPB^{\eps_K}/(\fa^{(K)})^{\eps_K}=\mathcal A_K\) and
\(\PPB^{\fS_K}/(\fa^{(C)})^{\fS_K}=\OO_{\overline Y_C}\), and the dual of a quotient
by a submodule is the orthogonal of the submodule, whether or not it is a
subbundle.
\end{proof}

We use the following sheaf version of Haiman's criterion
\cite[Thm.~3.1]{GKSX}.

\begin{lemma}[Haiman's criterion]\label{lem:haimancrit}
Let \(f\colon Y\to X\) be a proper morphism of noetherian schemes, \(F\) a
coherent sheaf on \(Y\), \(G\) a coherent sheaf on \(X\), and \(G\to f_*F\) a map.
Let \(z_1,\dots,z_c\) be functions on \(X\) with zero scheme \(Z\),
where \(c\ge2\), and suppose:
\begin{enumerate}
\item \(z_1,\dots,z_c\) is a regular sequence on \(G\) at the points of \(Z\);
\item \(f^*z_1,\dots,f^*z_c\) is a regular sequence on \(F\) at the points of
\(f^{-1}(Z)\);
\item \(R^if_*F=0\) for \(i\ge c-1\);
\item \(G\to Rf_*F\) is an isomorphism over \(X\smallsetminus Z\).
\end{enumerate}
Then \(G\to Rf_*F\) is an isomorphism.
\end{lemma}

\begin{proof}
By (4) the cone of \(G\to Rf_*F\) is supported on \(Z\), so it is
unchanged by derived local cohomology with support in \(Z\). By (1)
and (2), both \(R\mathcal H_Z(G)\) and
\(Rf_*R\mathcal H_{f^{-1}Z}(F)=R\mathcal H_Z(Rf_*F)\)
vanish in degrees below \(c\). The cone therefore has no cohomology
below \(c-1\), and (3) gives vanishing in all remaining degrees.
\end{proof}

\begin{theorem}\label{thm:loosen}
Let \(m\ge1\), and assume that (A) holds for \(\PFH_{m',m'-1}\) in all weights for
all \(m'\le m\). Let \(C\subset[m]\), \(K=C^c\), and \(b\ge0\).
\begin{enumerate}
\item If \(C\ne\emptyset\), then
\(Rg_{C,b,*}\OO_{\overline Y_{C,b}}=\OO_{\overline\Gamma_{C,b}}\)
for the map on \(\fS_K\)-quotients. If \(K\ne\emptyset\), then
\(Rg_{K,b,*}(\OO_{Y_{K,b}})^{\eps_K}=(\OO_{\Gamma_{K,b}})^{\eps_K}\)
for the map on \(\fS_K\)-quotients.
\item For every \(u\in U\), the sheaves \(\OO_{\overline Y_C}\) (\(C\ne\emptyset\)) and
\(\mathcal A_K\) (\(K\ne\emptyset\)) lie in
\(\operatorname{add}(\mathfrak T)\) on \(Y_u=\alpha^{-1}(\Spec\OO_{U,u})\), and near
\(\alpha^{-1}(u)\) they are isomorphic to sums of bundles
\(\Lambda^a\tilde\Theta\). Hence \(\alpha_*\OO_{\overline Y_C}=\OO_{\overline\Gamma_C}\) and
\(\alpha_*\mathcal A_K=(\OO_{\Gamma_K})^{\eps_K}\) are direct sums of the modules
\(M_a\) near \(u\).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) We prove both statements together by induction on \(m\), for all \(C\) and
\(b\). At the level \(m\) we first prove the statement for \(\OO_{\overline Y_{C,b}}\),
for all nonempty \(C\). The statement for \(\mathcal A_K\) with \(K=[m]\) then follows
from the case \(C=[m]\): the map \(g_{[m],b}\) is \(\fS_m\)-equivariant, taking
\(\eps\)-parts commutes with \(Rg_{[m],b,*}\), and
\((\OO_{Y_{[m],b}})^\eps=\mathcal A_{[m]}\otimes \mathsf q^*\BB^{\otimes b}\). Then we treat
\(\mathcal A_K\) for \(\emptyset\ne K\ne[m]\), so that \(C\ne\emptyset\) below. The sheaves \(\OO_{\overline Y_C}\) and \(\mathcal A_K\) are locally free on
\(\Hilb_{m-1,m}\), by (A) and Lemma~\ref{lem:Adual}. When \(C=[m]\) the
first is the pullback of the Procesi bundle. If \(m\le2\), the fibers of \(\alpha\) are points, and the
maps are isomorphisms \cite[Prop.~3.8]{GKSX}. Let \(m\ge3\). We apply
Lemma~\ref{lem:haimancrit} to \(\overline Y_{C,b}\to\overline\Gamma_{C,b}\) with
\(F=\OO_{\overline Y_{C,b}}\), and to \(Y_{K,b}/\fS_K\to\Gamma_{K,b}/\fS_K\) with
\(F=(\OO_{Y_{K,b}})^{\eps_K}\), and with \(G\) the corresponding sheaf on the
target. After a permutation we may assume \(C=[k]\). For the \(z_i\) we take the
\(\fS_K\)-invariant elements of \(\CC[\mathbf y]\) given by the differences
\(y_i-y_{i+1}\), \(i<k\), and the elementary symmetric functions of the
\(y_j-y_k\), \(j\in K\). They form a regular sequence of length \(c=m-1\) in
\(\CC[\mathbf y]\), cutting out the line \(y_1=\dots=y_m\).
\begin{itemize}
\item[(1)] \(G\) is a direct summand of \(\OO_{\Gamma_{C,b}}\) or of
\(\OO_{\Gamma_{K,b}}\), which are flat over \(\CC[\mathbf y]\). So the \(z_i\) form a
regular sequence on it.
\item[(2)] \(F\) is locally free over the smooth scheme \(\Hilb_{m-1,m}\), of
dimension \(2m\), so it is a maximal Cohen--Macaulay module over the finite
algebra \(\OO_{\overline Y_{C,b}}\), respectively \(\OO_{Y_{K,b}}^{\fS_K}\), that
acts on it. The zero locus of the \(z_i\) in each sheet, a copy of
\(X_{m-1,m}\) \cite[Prop.~3.5.6]{Hai}, has codimension \(m-1\)
\cite[Prop.~3.7]{GKSX}. So the \(f^*z_i\) form a regular sequence on \(F\).
\item[(3)] Since the target is finite over \(U\), it suffices to show
\(R^i\alpha_*F=0\) for \(i\ge m-2\), viewing \(F\) as a sheaf on
\(\Hilb_{m-1,m}\). Near \(u\in U\), choose \(r\) generators of \(\kappa\),
where \(r\) is the dimension of the socle at \(u\). Then \(\alpha\) factors
as a closed immersion into \(\PP^{r-1}_U\) followed by projection, as in
\cite[Prop.~3.8]{GKSX}. The pushforward of \(F\) along this immersion is a
quotient of the pullback of a vector bundle on \(U\). Indeed \(F\) is a
quotient of \(\mathsf p^*(\PPB_m\otimes\BB_m^{\otimes b})\) by restriction and
the character projector. For \(r\ge2\), the long exact sequence for
this quotient on projective space gives vanishing in degrees
\(i\ge r-1\). Since \(r(r+1)/2\le m\) \cite[Prop.~3.5.3]{Hai} and \(m\ge3\), we
have \(r-1\le m-2\).
For \(r=1\) the map is finite and all higher direct images vanish.
\item[(4)] Let \(\gamma\) be a point of the target outside \(Z\), and \(\tilde\gamma\)
a point of \(\Gamma_{C,b}\) (respectively \(\Gamma_{K,b}\)) over it. Let \(I\) be
the set of positions \(i\) with \(y_i\) equal to the \(y\)-coordinate of the mark at
\(\tilde\gamma\), and \(I'=[m]\smallsetminus I\), which is nonempty. The mark is
\(P_{f(0)}\) with \(f(0)\in C\cap I\) (respectively \(K\cap I\)). On the open subset
\(\Omega\) of the source and the target where the points with positions in \(I\) are
distinct from those with positions in \(I'\), \(\Hilb_{m-1,m}\) is locally the product of
\(\Hilb_{|I|-1,|I|}\) and \(\Hilb_{|I'|}\), and the schemes \(Y_{C,b}\),
\(\Gamma_{C,b}\) split into disjoint unions, over the distributions of
\(Q_1,\dots,Q_b\) between \(I\) and \(I'\), of products of a scheme of the same
kind for \(|I|<m\) points and \(C\cap I\) with a scheme
\(X_{|I'|}\times_{\Hilb_{|I'|}}Z_{|I'|}^{\,b'}\), on which the map is an isomorphism
\cite{Hai}; likewise for \(K\). The group \(\fS_K\) does not preserve \(\Omega\), but
the stabilizer of \(\tilde\gamma\) in \(\fS_K\) lies in
\(G'=\fS_{K\cap I}\times\fS_{K\cap I'}\), which preserves \(\Omega\). So the
quotient map \(\Omega/G'\to\Gamma/\fS_K\) is étale at the image of
\(\tilde\gamma\), and since invariants commute with flat base change, near \(\gamma\)
the map is the base change of its \(G'\)-quotient over \(\Omega\). The latter is
the product of the \(\fS_{K\cap I}\)-quotient (respectively the
\(\eps_{K\cap I}\)-part) of the map for the cluster \(I\) with the
\(\fS_{K\cap I'}\)-quotient (respectively \(\eps_{K\cap I'}\)-part) of an
isomorphism. The first is an isomorphism by the induction hypothesis at the
level \(|I|<m\); there \(C\cap I\ne\emptyset\) for the first statement, as the mark
lies in \(C\cap I\), and \(K\cap I\ne\emptyset\) for the second, possibly with
\(K\cap I=I\), a case that the induction covers. So the product is an isomorphism.
\end{itemize}
So Lemma~\ref{lem:haimancrit} gives (1).

(2) Write \(\mathsf p\colon\Hilb_{m-1,m}\to\Hilb_m\) and \(\LL=I_{m-1}/I_m\). Since
\(U\to\Hilb_m\) is finite, the vanishing of \(R^{>0}\alpha_*\) and of \(R^{>0}\mathsf p_*\)
are equivalent. For \(K=[m]\), \(\mathcal A_K\cong\OO(1)\) is trivial on \(Y_u\) and its
direct image is \(\OO(1)\otimes\OO_U\), which is \(M_0\) near \(u\).
For \(K=\emptyset\), the bundle \(\OO_{\overline Y_C}=\mathsf p^*\PPB_m\)
is also trivial on \(Y_u\) and its direct image is a sum of \(M_0\)'s.
Now assume \(0<|K|<m\). Let \(G\) be \(\OO_{\overline Y_C}\) or \(\mathcal A_K\).
For \(G=\OO_{\overline Y_C}\) put \(G'=\mathcal A_K\), and conversely.

\emph{Step 1.} \(R^{>0}\mathsf p_*(G\otimes \mathsf q^*\BB^{\otimes b})=0\), and
\(\mathsf p_*(G\otimes \mathsf q^*\BB^{\otimes b})\) is the direct image of \(\OO_{\overline\Gamma_{C,b}}\),
respectively \((\OO_{\Gamma_{K,b}})^{\eps_K}\), by (1). Taking the parts that
alternate in \(Q_1,\dots,Q_b\), the same holds for \(G\otimes \mathsf q^*\Lambda^b\BB\).
Since \(\Gamma_{C,b}\) is a closed subscheme of \(\Gamma_C\times_{\Hilb_m}U^b\), the
map \(\mathsf p_*G\otimes\Lambda^b\BB_m\to \mathsf p_*(G\otimes \mathsf q^*\Lambda^b\BB)\) induced by
\(\mathsf p^*\BB_m\to \mathsf q^*\BB\) is surjective; likewise for \(K\).

\emph{Step 2.} \(R^{>0}\mathsf p_*(G\otimes \mathsf q^*\Lambda^b\BB\otimes\LL)=0\). Tensor
\(0\to \mathsf q^*\Lambda^b\BB\otimes\LL\to \mathsf p^*\Lambda^{b+1}\BB_m\to \mathsf q^*\Lambda^{b+1}\BB\to0\)
with \(G\), apply \(R\mathsf p_*\), and use Step 1 and the projection formula, as in
\cite[Prop.~4.6]{GKSX}.

\emph{Step 3.} \(R^{>0}\mathsf p_*(G\otimes(\mathsf q^*\Lambda^b\BB)^\vee)=0\), because
\((\mathsf q^*\Lambda^b\BB)^\vee\cong \mathsf q^*\Lambda^{m-1-b}\BB\otimes\LL\otimes \mathsf p^*\det\BB_m^\vee\)
\cite[Cor.~4.7]{GKSX}.

\emph{Step 4.} \(R^{>0}\mathsf p_*(G^\vee\otimes \mathsf q^*\Lambda^b\BB)=0\). By
Lemma~\ref{lem:Adual}, \(G^\vee\) is \((\fa^{(K)})^{\eps_K}(-1)\), respectively
\(\MM_{|K|}(-1)=(\fa^{(C)})^{\fS_K}(-1)\), with \(\OO(1)\) pulled back from
\(\Hilb_m\). It sits in an exact sequence \(0\to G^\vee(1)\to\PPB^{\chi}\to G'\to0\),
with \(\chi=\eps_K\), respectively the trivial character of \(\fS_K\). Tensor with
\(\mathsf q^*\Lambda^b\BB\). The middle term has no higher direct images and its direct
image is \((\PPB_m\otimes \mathsf p_*\mathsf q^*\Lambda^b\BB)^\chi\), by the projection formula and
the invariant part of \cite[Cor.~4.5]{GKSX}; it surjects onto the direct image of
the last term, which is the restriction from \(\Gamma_{[m],b}\) to the closed
subscheme \(\Gamma_{K,b}\) or \(\Gamma_{C,b}\), followed by the projection to the
\(\chi\)-part; and the last term has no higher direct images by Step 1 for
\(G'\).

\emph{Step 5.} On \(Y_u\), \(\mathsf q^*\BB\cong\tilde\Theta\oplus\OO^{m-r}\)
\cite[Lemma~4.8]{GKSX}, so each \(\Lambda^a\tilde\Theta\) is a direct summand of
\(\mathsf q^*\Lambda^a\BB\). Since \(Y_u\) is proper over an affine scheme, Steps 3 and 4
give \(\operatorname{Ext}^{>0}(\mathfrak T,G)=0=\operatorname{Ext}^{>0}(G,\mathfrak T)\)
on \(Y_u\), and \(G\in\operatorname{add}(\mathfrak T)\) by \cite[Thm.~4.1,
Lemma~4.4]{GKSX}. By Lemma~\ref{lem:rigid}(2), \(G\) is a sum of bundles
\(\Lambda^a\tilde\Theta\) near \(\alpha^{-1}(u)\), so its direct image is a sum of
the \(M_a\) of Proposition~\ref{thm:split}. For \(b=0\), (1) identifies the direct
images.
\end{proof}

For \(|C|=1\) and \(b\ge0\), (1) is \cite[Thm.~A]{GKSX}, and for \(C=[m]\) it holds
without hypothesis: the direct image of \(\OO_{Y_{[m],b}}\) is
\(\mathsf p^*\PPB_m\otimes \mathsf q^*\BB^{\otimes b}\), whose higher direct images vanish by the
invariant part of \cite[Cor.~4.5]{GKSX}.

\section{The raising sequence on fixed-point fibers}\label{sec:free}
Let \(m=n-1\ge1\), let \(\Lambda=(\nu\subset\tau)\) be a fixed point
of \(P_1\), and let \(\Phi=g^{-1}(\Lambda)\). The map \(h\) identifies
\(\Phi\) with the socle fiber of \(\alpha\) over \(u=(I_\nu,0)\),
also denoted by \(\Psi_\nu\). Its fixed points are the flags
\((\nu-c\subset\nu\subset\tau)\) for the removable corners \(c\) of \(\nu\).

\begin{corollary}\label{cor:loosen}
Assume (A) at all levels \(\le m\). For
\(\mathcal S=h^*\MM_{(m)}\), its restriction to \(\Phi\) belongs to
\(\operatorname{add}(\mathfrak T^\vee)\), and the restriction of
\(g^*\WW^-_E/\mathcal S\) belongs to \(\operatorname{add}(\mathfrak T)\).
Moreover \(R^{>0}g_*\mathcal S=0\) near \(\Lambda\).
\end{corollary}

\begin{proof}
In weight \(j\), \(1\le j\le m\), put \(K=\{m-j+1,\ldots,m\}\) and
\(C=K^c\). By Lemma~\ref{lem:Adual}, the marking condition uses
\(\MM_{(m),j}=\mathcal A_K^\vee(1)\), with quotient
\(\OO_{\overline Y_C}\) in \(\PPB_{(m)}^{\fS_K}\). By
Theorem~\ref{thm:loosen}(2), each of \(\mathcal A_K|_\Phi\) and
\(\OO_{\overline Y_C}|_\Phi\) belongs to \(\operatorname{add}(\mathfrak T)\),
where the latter is zero if \(C=\emptyset\). The line bundle \(\OO(1)\)
in the marking condition is pulled back from \(\Hilb_m\), so it is
trivial on \(\Phi\). Applying \(\ell^j\otimes\bW'_{m-j}\) preserves
these bundle types. In weight zero the marked part vanishes and the
quotient is trivial on \(\Phi\).

The conormal bundle of \(\Phi\) in \(\cT\) is a sum of trivial bundles
and copies of \(\Theta\). Since each \((\Lambda^a\Theta)^\vee\) is
\(\Lambda^{r-1-a}\Theta(-1)\) for \(r=\dim\Phi+1\), its tensor product
with any symmetric power of the conormal bundle has no higher
cohomology by \(0\)-regularity. Formal functions, as in
Lemma~\ref{lem:rigid}(1), now gives the vanishing.
\end{proof}

\begin{corollary}\label{cor:reduction}
Suppose that \(\MM\) is locally free near \(\Lambda\), that (A) holds for
\(\PFH_{n-1,n-2}\) near \(\Psi_\nu\), and that \(R^ig_*\mathcal S=0\) for \(i>0\). Then
\[
 \Frob\big(\MM\otimes k(\Lambda)\big)=y\,\omega_b\,\tH_\nu[X+y]
   +y\sum_c\zeta_{b,c}\,\Frob\big(M_{(\nu-c\subset\nu)}\big).
\]
If (B) holds at the points \((\nu-c\subset\nu)\), this is \(y\,\tF_\Lambda\).
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:raise}(2) there is an exact sequence
\(0\to\LL_1\otimes\WW^-\to\MM'\to g_*\mathcal S\to0\), in which \(\MM'\cong
\ell^{-1}\otimes\MM\) and \(\LL_1\otimes\WW^-\) are locally free. Take classes of
derived restrictions to \(\Lambda\) in the representation ring of \(T\times\sP\).
The first term gives \(\omega_b\tH_\nu[X+y]\), the character of \(\bW_{n-1}(R_\nu)\)
twisted by the weight of \(\LL_1\). Since \(g_*\mathcal S=Rg_*\mathcal S\) and \(\cT\)
is smooth (Corollary~\ref{cor:model}(1)), the class of the derived restriction of
\(Rg_*\mathcal S\) is given by the localization formula in equivariant
\(K\)-theory \cite[Ch.~5]{CG}: for the proper map \(\iota\colon\cT\to E\subset P_1\),
\[
 [\iota_*\mathcal S]|_\Lambda=\sum_f[\mathcal S_f]\,
 \frac{\lambda_{-1}(T^\vee_\Lambda P_1)}{\lambda_{-1}(T^\vee_f\cT)},
\]
the sum over the fixed points \(f=(\nu-c\subset\nu\subset\tau)\) of \(\Phi\), where
cotangent spaces carry the weights of coordinate functions. By
Corollary~\ref{cor:model}(4) the ratio is \(\zeta_{b,c}\), and by (A) one level down
the fibers \(\mathcal S_f\) are the \(M_{(\nu-c\subset\nu)}\). Multiplying by the character
\(y\) of \(\ell\) gives the formula. The last statement is the raising formula
Lemma~\ref{lem:raising-id}.
\end{proof}

\section{The subbundle statement}\label{sec:sub}
By Lemma~\ref{lem:Adual}, (A) is equivalent to local freeness of the
alternating sheaves \(\mathcal A_K\). To deduce it at the level \(n\)
from (A) at all earlier levels, we use a product identity for ideals
on the isospectral Hilbert scheme of \(n-1\) points.

\subsection{An alternating identity}\label{ssec:altid}
Let \(X=X_m\). For \(b\in[m]\) let \(\mathfrak n_b=(x_b,y_b)\OO_X\), and for
\(T\subset[m]\) put
\[
 N_T=\textstyle\bigcap_{b\in T}\mathfrak n_b,\qquad
 \Pi_T=\prod_{b\in T}\mathfrak n_b ,
\]
with \(N_\emptyset=\Pi_\emptyset=\OO_X\).

We collect four facts about \(X\).
\begin{enumerate}
\item[(i)] Let \(b\in[m]\) and \(Z_b=\{P_b=0\}\). Translating all points by
\(-P_b\) gives an isomorphism \(X\cong\CC^2\times Z_b\), under which
\((I,P)\mapsto P_b\) is the first projection. Since \(X\) is reduced,
irreducible and Cohen--Macaulay of dimension \(2m\) \cite[Thm.~3.1]{Hai}, so is
\(Z_b\), of dimension \(2m-2\).
\item[(ii)] Hence \(\mathfrak n_b\) is the prime ideal of \(Z_b\), of height
two, and \(x_b,y_b\) is an
\(\OO_X\)-regular sequence. Let \(K_b=[\OO_X\to\OO_X^2]\) be the Koszul
resolution of \(\mathfrak n_b\).
\item[(iii)] For \(\emptyset\ne K\subset[m]\), the closed set where
\(P_i=0\) for all \(i\in K\) has dimension at most \(2m-|K|-1\). If exactly
\(j\ge|K|\) points are at the origin, the punctual part has dimension
\(j-1\) \cite{Bri} and the other points contribute \(2(m-j)\). Let
\(X_0\) be the set where all points are at the origin. It has codimension
\(m+1\).
\item[(iv)] Near a point at which the points in \(K_0\subset[m]\) are at the
origin and the others are not, \(X\) is the product of \(X_{K_0}\) and an
isospectral Hilbert scheme of the other points \cite[Lemma~3.3.1]{Hai}. There
\(\mathfrak n_b\) is the unit ideal for \(b\notin K_0\).
\end{enumerate}

\begin{lemma}\label{lem:koszulT}
For every \(T\subset[m]\), the complex \(K_T=\bigotimes_{b\in T}K_b\) is a
free resolution of \(\Pi_T\) of length \(|T|\). In particular
\(\Pi_T\cong\bigotimes_{b\in T}\mathfrak n_b\).
\end{lemma}

\begin{proof}
We induct on \(|T|\); the case \(|T|=1\) is (ii). Let \(T\) satisfy the
lemma for all its subsets, and let \(c\notin T\).

\emph{Claim: no associated prime \(\fp\) of \(\OO_X/\Pi_T\) contains
\(\mathfrak n_c\).} Let \(K_0=\{i:\mathfrak n_i\subset\fp\}\), and suppose
\(c\in K_0\). Since \(\fp\) lies in the support, \(T\cap K_0\ne\emptyset\).
At \(\fp\) the ideals \(\mathfrak n_b\), \(b\in T\smallsetminus K_0\), are the
unit ideal, so \((\OO/\Pi_T)_\fp=(\OO/\Pi_{T\cap K_0})_\fp\). By induction
the latter has projective dimension at most \(|T\cap K_0|+1\). Since \(\fp\)
is associated and \(X\) is Cohen--Macaulay, the Auslander--Buchsbaum
formula gives \(\operatorname{codim}\fp\le|T\cap K_0|+1\le|K_0|\), because
\(c\in K_0\smallsetminus T\). By (iii), \(\operatorname{codim}\fp\ge|K_0|+1\).
This is a contradiction.

By the claim, \(\mathfrak n_c\) contains a nonzerodivisor on
\(\OO/\Pi_T\), so
\[
 H_1(x_c,y_c;\Pi_T)\cong H_2(x_c,y_c;\OO/\Pi_T)=0 .
\]
Here we use \(H_{1}(x_c,y_c;\OO)=H_2(x_c,y_c;\OO)=0\). Also
\(H_2(x_c,y_c;\Pi_T)=0\), since \(\Pi_T\) is torsion-free. As
\(K(x_c,y_c)\) resolves \(\OO/\mathfrak n_c\), this gives
\(\operatorname{Tor}_{\ge1}(\Pi_T,\OO/\mathfrak n_c)=0\). Hence
\(\operatorname{Tor}_{\ge1}(\Pi_T,\mathfrak n_c)=0\), and
\(\Pi_T\otimes\mathfrak n_c\to\Pi_T\mathfrak n_c\) is an isomorphism. So
\(K_T\otimes K_c\) resolves \(\Pi_{T\cup c}\).
\end{proof}

\begin{theorem}[Alternating identity]\label{thm:altid}
For all \(m\ge1\) and \(T\subset[m]\),
\[
 N_T^{\eps_T}=\Pi_T^{\eps_T}\qquad\text{as subsheaves of }\OO_{X_m}.
\]

\end{theorem}

\begin{proof}
Induction on \(m\); the case \(m=1\) is trivial.

\emph{The case \(T=[m]\).} Push forward to \(\Hilb_m\) along the projection \(\rho\colon X\to\Hilb_m\). The
alternating part of \(\PPB\) is the line bundle \(\Lambda^m\BB\). As
\(\PPB\) is a quotient of \(\BB^{\otimes m}\), \(\rho_*\Pi^{\eps}\) is the
image of \(\Lambda^m(\fm_0\BB)\to\Lambda^m\BB\), where
\(\fm_0\BB=(x,y)\BB\). Here \(\BB/\fm_0\BB=\OO_{D_0}\), where
\(D_0=\{I:0\in\operatorname{Supp}I\}\) is the fiber over \(0\) of the map
\(U\to\CC^2\). As in (i), translation identifies \(U\) with \(\CC^2\times D_0\);
since \(U\) is reduced and irreducible, so is \(D_0\), and it has codimension two. Choose locally a surjection from a free
module onto \(\fm_0\BB\). The image of \(\Lambda^m(\fm_0\BB)\) is then
generated by the maximal minors of a presentation of \(\OO_{D_0}\). By the
invariance of Fitting ideals, it is
\(\operatorname{Fitt}_0(\OO_{D_0})\Lambda^m\BB=I_{D_0}\Lambda^m\BB\).

On the other hand, \(\rho_*N^{\eps}\supset I_{D_0}\Lambda^m\BB\). The
image of \(\rho_*N^\eps\) in
\((\PPB\otimes\OO_{D_0})^\eps=\Lambda^m\BB\otimes\OO_{D_0}\) consists of
sections that vanish on \(\rho^{-1}(D_0)_{\rm red}\). It lies in the
\(\eps\)-part of the nilradical, which is torsion on \(D_0\) because
\(\rho\) is étale over the generic point of \(D_0\). But
\(\Lambda^m\BB\otimes\OO_{D_0}\) is torsion-free on the reduced scheme
\(D_0\), so the image is zero and \(\rho_*N^\eps=I_{D_0}\Lambda^m\BB\).

\emph{The case \(|T|\le m-1\).} Let \(\mathcal T=N_T^\eps/\Pi_T^\eps\).

\emph{Support.} Let \(\xi\notin X_0\), and let \(K_0\ne[m]\) be the set of
points at the origin at \(\xi\). The stabilizer of \(\xi\) in \(\fS_T\) is
contained in \(\fS_{T\cap K_0}\times\fS_{T\smallsetminus K_0}\). By (iv),
near the orbit of \(\xi\) the sheaf \(\mathcal T\) is induced from the
product of \(N_{T\cap K_0}^{\eps}/\Pi_{T\cap K_0}^{\eps}\) on \(X_{K_0}\)
with the alternating functions of the remaining factor. The first sheaf
vanishes by the induction hypothesis, applied for \(|K_0|<m\) points, in
either of the two cases. So \(\mathcal T\) is supported on \(X_0\).

\emph{Depth.} By Lemma~\ref{lem:koszulT}, \(\Pi_T\) has a free resolution
of length \(|T|\). Since \(\operatorname{depth}_{X_0}\OO_X=m+1\) by (iii),
\(\operatorname{depth}_{X_0}\Pi_T\ge m+1-|T|\ge2\). The set \(X_0\) is
\(\fS_T\)-stable and \(\Pi_T^\eps\) is a direct summand of \(\Pi_T\) over
\(\OO_X^{\fS_T}\), so \(\Pi_T^\eps\) has the same bound. Since
\(N_T^\eps\subset\OO_X\) has no sections supported on \(X_0\),
\(\mathcal T=H^0_{X_0}(\mathcal T)\) injects into
\(H^1_{X_0}(\Pi_T^\eps)=0\). So \(\mathcal T=0\).

\end{proof}

\subsection{The subbundle statement at the level \texorpdfstring{\(n\)}{n}}
\label{ssec:tighten}

\begin{theorem}\label{thm:tighten}
Assume (A) at all levels \(\le n-1\), where \(n\ge2\). Then (A)
holds at level \(n\).
\end{theorem}

\begin{proof}
Let \(J=\{n-j+1,\ldots,n\}\), \(J'=J\smallsetminus\{n\}\), and \(m=n-1\).
For \(j=1\), \(\mathcal A_J=\PPB^-\), so (A) follows from
Lemma~\ref{lem:Adual}. For \(j\ge2\), use the description of
\(\mathcal A_J\) from Proposition~\ref{prop:slater}.

On \(X_m\times\CC^2\), let \(\Gamma'_b=\{(I,P,R):P_b=R\}\), and let
\(\Gamma'=\bigcup_{b\in J'}\Gamma'_b\) with the reduced structure.
Translating all points by \(-R\) identifies \(I(\Gamma'_b)\) with
\(\mathfrak n_b\OO_{X_m\times\CC^2}\). Theorem~\ref{thm:altid} therefore gives
\[
 I(\Gamma')^{\eps_{J'}}=
 \left(\prod_{b\in J'}I(\Gamma'_b)\right)^{\eps_{J'}} .
\]
The map \(W\to X_m\times\CC^2\) is the base change of
\(P_1\to \Hilb_m\times\CC^2\), and \(I(\Gamma'_b)\OO_W=\mathfrak i_b\).
For an \(\fS_{J'}\)-stable ideal, the alternating part of its extension
is the image of the pullback of its alternating part: the sign
projector commutes with pullback over \(\Hilb_m\times\CC^2\)
and with taking images. Thus
\[
 \mathcal A_J=(I(\Gamma')\OO_W)^{\eps_{J'}},\qquad
 (\PPB^-)^{\eps_{J'}}/\mathcal A_J=
 (\OO_{E\times_U\Gamma'})^{\eps_{J'}}.
\]
Here \(\Gamma'=\Gamma_{J',0}\) of Section~\ref{sec:direct}.
By Theorem~\ref{thm:loosen}(2) at level \(m\), its alternating
structure sheaf, viewed on \(U\), is locally a direct sum of the
\(M_a\). The quotient above is its pullback along \(\beta\colon E\to U\).
It is maximal Cohen--Macaulay over \(E\) by Lemma~\ref{lem:det}(1).
Since \(E\) is a Cartier divisor in the smooth \(P_1\), the quotient
has projective dimension at most one over \(P_1\). Hence
\(\mathcal A_J\), the kernel of a locally free presentation of the
quotient, is locally free. Apply Lemma~\ref{lem:Adual}.
\end{proof}

\begin{theorem}\label{thm:main}
For every \(n\ge1\):
\begin{enumerate}
\item \(\MM\) is a subbundle of \(\WW\) on \(\PFH_{n,n-1}\).
\item At every fixed point \(\Lambda\), \(M_\Lambda\) has Frobenius
series \(y\,\tF_\Lambda(X\mid y)\).
\end{enumerate}
\end{theorem}

\begin{proof}
For \(n=1\), the marking condition gives \(\MM=\ell\otimes\OO\)
inside \(\WW=V\otimes\OO\), and \(\tF_{(\emptyset\subset(1))}=1\).
For \(n\ge2\), (A) at the earlier levels gives (A) at level \(n\) by
Theorem~\ref{thm:tighten}, and gives the vanishing in
Corollary~\ref{cor:loosen}. The fiber of \(\MM\) is now \(M_\Lambda\),
so Corollary~\ref{cor:reduction} and (B) at level \(n-1\) prove (B)
at level \(n\).
\end{proof}

\part*{Part II. Demazure flags}

\section{Parabolic modules and the dominance filtration}\label{sec:pmod}
Fix \(n_0\ge1\) and \(V=\ell\oplus V'\) with \(\dim V'\ge n_0\) for
the induction over \(n\le n_0\). Use the orders fixed in
Section~\ref{sec:setting}.

\subsection{Parabolic Demazure modules}
For the Levi \(\sL=GL(\ell)\times GL(V')\), write
\(L(j,\mu)=\ell^j\otimes S_\mu(V')\) and \(H_{j,\mu}(X)=\Hom_\sL(L(j,\mu),X)\).
The branching rule \cite[Thm.~2.1 and Rem.~2.2]{Mol} gives the multiplicity-free decomposition
\[
 S_\kappa(V)=\bigoplus_{\kappa/\mu\ \text{horizontal}} S_\kappa(V)[\mu],
 \qquad S_\kappa(V)[\mu]\cong L(|\kappa/\mu|,\mu).
\]
Here and below a horizontal strip has at most one box in each column.
For a part size \(c>0\) of \(\kappa\), let \(D_c(\kappa)\) be the
\(\sP\)-submodule generated by \(S_\kappa(V)[\kappa\smallsetminus c]\),
where \(\kappa\smallsetminus c\) is \(\kappa\) with a part \(c\) deleted.
Put \(D_0(\kappa)=S_\kappa(V)\) and \(\kappa\smallsetminus0=\kappa\).

The Lie algebra of the unipotent radical sends \(S_\kappa(V)[\mu]\) to
the sum of the branching components obtained by deleting one box from \(\mu\).
Indeed, in this paragraph only, take the distinguished line to be spanned by
the last basis vector, with \(k=\dim V'\). The radical
is spanned by \(GL(V')\)-conjugates of \(E_{k+1,k}\), whose Gelfand--Tsetlin
formula lowers one entry of the row \(\mu\) \cite[Thm.~2.3, eq.~(2.7)]{Mol}.
For a deletion in row \(i\) such that \(\kappa/(\mu-\mathbf e_i)\) is still a
horizontal strip, take the next lower row to be
\((\mu_2,\ldots,\mu_k)\), which interlaces both \(\mu\) and
\(\mu-\mathbf e_i\). The coefficient of that deletion is nonzero:
\(\mu_i-i\ne\mu_{j+1}-j\) for \(1\le j<k\), by monotonicity for \(j\ne i\)
and by \(\mu_i>\mu_{i+1}\) for \(j=i\). Since the image of the radical
action is \(\sL\)-stable, every such component occurs.
Intermediate partitions between \(\mu\) and \(\kappa\smallsetminus c\)
interlace \(\kappa\) whenever both endpoints do. Thus
\[
 D_c(\kappa)=\bigoplus_{\substack{\kappa/\mu\ \text{horizontal}\\
                         \mu\subset\kappa\smallsetminus c}} S_\kappa(V)[\mu].
\]
The containment \(\mu\subset\kappa\smallsetminus c\) says that
\(\kappa/\mu\) meets every column from \(1\) through \(c\).
Consequently these modules form a chain decreasing with \(c\).
Write \(c(\mu)\) for the largest part size with this property, or \(0\)
if there is none. Then \(S_\kappa(V)[\mu]\subset D_c(\kappa)\) exactly when
\(c\le c(\mu)\), and \(c(\kappa\smallsetminus c)=c\).
The extremal vector \(v_{(c)}\) of weight \((c,\kappa\smallsetminus c)\)
belongs to the generating Levi component and hence generates \(D_c(\kappa)\),
also for \(c=0\) by the same branching argument. Figure~\ref{fig:demazure}(a)
shows the case \(\kappa=(3,1)\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
  \newcommand{\ydiag}[3]{%
    \begin{scope}[shift={#1},x=.42cm,y=.42cm]
      \edef\yshaded{#3}\foreach \r/\c in \yshaded {\ifnum\r>0 \fill[blue!25] (\c-1,-\r+1) rectangle (\c,-\r);\fi}
      \foreach \l [count=\i] in {#2} {\foreach \j in {1,...,\l} {\draw (\j-1,-\i+1) rectangle (\j,-\i);}}
    \end{scope}}
  \node[font=\small\bfseries,anchor=west] at (-0.6,1.25) {(a) the Levi components of \(S_{(3,1)}(V)\)};
  \draw[rounded corners=4pt,black!45] (-0.45,0.65) rectangle (14.15,-2.15);
  \node[anchor=north west,black!70] at (-0.45,0.65) {\(D_0\)};
  \draw[rounded corners=4pt,blue!60!black] (6.95,0.5) rectangle (14.0,-2.0);
  \node[anchor=north west,blue!60!black] at (6.95,0.5) {\(D_1\)};
  \draw[rounded corners=4pt,blue!60!black,line width=.9pt] (11.65,0.35) rectangle (13.85,-1.85);
  \node[anchor=north west,blue!60!black] at (11.65,0.35) {\(D_3\)};
  \foreach \x/\sh/\mval/\Lt/\cc in {
      0.4/{0/0}/{(3,1)}/{L(0,(3,1))}/0,
      2.75/{1/3}/{(2,1)}/{L(1,(2,1))}/0,
      5.1/{1/2,1/3}/{(1,1)}/{L(2,(1,1))}/0,
      7.65/{2/1}/{(3)}/{L(1,(3))}/1,
      10.0/{1/3,2/1}/{(2)}/{L(2,(2))}/1,
      12.35/{1/2,1/3,2/1}/{(1)}/{L(3,(1))}/3}
  { \ydiag{(\x,0)}{3,1}{\sh}
    \node at (\x+0.63,-1.15) {\(\Lt\)};
    \node at (\x+0.63,-1.6) {\(c(\mu)=\cc\)}; }
\end{tikzpicture}

\vspace{6pt}
\begin{tikzpicture}[font=\small]
  \newcommand{\ydiag}[3]{%
    \begin{scope}[shift={#1},x=.42cm,y=.42cm]
      \edef\yshaded{#3}\foreach \r/\c in \yshaded {\ifnum\r>0 \fill[blue!25] (\c-1,-\r+1) rectangle (\c,-\r);\fi}
      \foreach \l [count=\i] in {#2} {\foreach \j in {1,...,\l} {\draw (\j-1,-\i+1) rectangle (\j,-\i);}}
    \end{scope}}
  \node[font=\small\bfseries,anchor=west] at (-0.6,0.75) {(b) Pieri and dominance for \(\rho=(2,1)\)};
  \ydiag{(0,0)}{3,1}{1/3}   \node at (0.63,-1.75) {\(\rho^{(2)}\)};
  \node at (2.15,-0.4) {\(\rhd\)};
  \ydiag{(2.9,0)}{2,2}{2/2} \node at (3.32,-1.75) {\(\rho^{(1)}\)};
  \node at (4.45,-0.4) {\(\rhd\)};
  \ydiag{(5.1,0)}{2,1,1}{3/1} \node at (5.52,-1.75) {\(\rho^{(0)}\)};
  \node[anchor=west,align=left] at (7.0,-0.55)
    {\(\ell\otimes D_2(\rho)=(\ell\otimes S_\rho(V))\cap S_{(3,1)}(V)\)\\[2pt]
     \(\ell\otimes D_1(\rho)=(\ell\otimes S_\rho(V))\cap\big(S_{(3,1)}(V)\oplus S_{(2,2)}(V)\big)\)\\[2pt]
     \(\ell\otimes D_0(\rho)=\ell\otimes S_\rho(V)\)};
\end{tikzpicture}
\caption{(a) The six Levi components \(S_{(3,1)}(V)[\mu]\cong L(|\kappa/\mu|,\mu)\) of
\(S_\kappa(V)\), \(\kappa=(3,1)\), with the horizontal strip \(\kappa/\mu\) shaded. The
component lies in \(D_c(\kappa)\) exactly when the strip meets the columns
\(1,\dots,c\), that is, when \(c\le c(\mu)\). So \(D_1(\kappa)=L(1,(3))\oplus
L(2,(2))\oplus L(3,(1))\) and \(D_3(\kappa)=L(3,(1))\).
(b) Lemma~\ref{lem:pieridom} for \(\rho=(2,1)\): the summands of \(V\otimes
S_\rho(V)\) are obtained by adding a box (shaded) in column \(c+1\), and they
decrease in dominance as \(c\) decreases.}
\label{fig:demazure}
\end{figure}

For \(c=0\) or a part size \(c\) of \(\rho\), let \(\rho^{(c)}\) be \(\rho\) with a box added in
column \(c+1\), and let \(\kappa^{\downarrow c}\), for \(c>0\), be \(\kappa\)
with the removable box in column \(c\) deleted. Write \(c^+\) for the next
larger part size, with \(D_{c^+}=0\) when there is none. The Levi types of
\(D_c(\rho)/D_{c^+}(\rho)\) correspond to horizontal strips \(\rho/\mu\)
that meet columns \(1,\dots,c\) and omit column \(c+1\). Indeed, the
columns from \(c+1\) through \(c^+\) have equal height in \(\rho\),
so meeting the first of them forces the strip to meet all of them.
Adding the box in column \(c+1\) identifies these strips with those for
\(D_{c+1}(\rho^{(c)})\), increasing the exponent of \(y\) by one. In particular
\begin{equation}\label{eq:pieriDchar}
 \ch D_{c+1}(\rho^{(c)})=y\,\ch\big(D_c(\rho)/D_{c^+}(\rho)\big).
\end{equation}

Write \(s_{\kappa,c}=s_{(c;\kappa\smallsetminus c)}\) for Lapointe's Schur
functions with one distinguished variable, \(c\) being \(0\) or a part size of
\(\kappa\), and \(s^*_{\kappa,c}\) for their duals. In Lapointe's conventions the
distinguished variable is \(x_1=y\), so his Schur functions in all variables are
the \(s_\mu[U]\), \(U=X+y\); the functions \(y^bs_\mu[U]\) form an orthonormal basis
\cite[(5.3)]{Lap}, and \(\langle s_\Lambda,s^*_\Omega\rangle=\delta_{\Lambda\Omega}\)
\cite[Def.~20]{Lap}. We claim
\begin{equation}\label{eq:lapSchur}
 \sum_{c\ge0}s_{\kappa,c}=s_\kappa[U],\qquad
 \sum_{d\ge c}s_{\kappa,d}=y\,s_{(c-1;\kappa\smallsetminus c)}\quad(c>0),
\end{equation}
where the sums run over the part sizes of \(\kappa\) and, in the first sum, \(0\).
The first identity is \cite[Prop.~24, (6.4)]{Lap} for the inclusion of
symmetric functions. For the second, iterating \cite[Prop.~16]{Lap} gives
\(s^*_{\kappa,d}=s_\kappa[U]+y\sum_{0<e\le d}s^*_{(e-1;\kappa\smallsetminus e)}\),
the sum over the part sizes \(e\) of \(\kappa\). The adjoint \(y^\perp\) of
multiplication by \(y\) kills \(s_\kappa[U]\) and inverts multiplication by \(y\),
so \(y^\perp s^*_{\kappa',d}=\sum_{0<e\le d}s^*_{(e-1;\kappa'\smallsetminus e)}\).
Hence the coefficient of \(s_{\kappa',d}\) in \(y\,s_{(c-1;\kappa\smallsetminus c)}\),
which is \(\langle s_{(c-1;\kappa\smallsetminus c)},y^\perp s^*_{\kappa',d}\rangle\),
is \(1\) if \(\kappa'=\kappa\) and \(c\le d\), and \(0\) otherwise.
The characters \(\ch(D_c(\kappa)/D_{c^+}(\kappa))\) obey the same
recurrences by telescoping and \eqref{eq:pieriDchar}, since
\(\kappa=(\kappa^{\downarrow c})^{(c-1)}\). Starting from the empty partition,
induction on \(|\kappa|\) and differences of consecutive sums in
\eqref{eq:lapSchur} identify them with \(s_{\kappa,c}\). Hence for \(c>0\),
\[
 \ch D_c(\kappa)=y\,s_{(c-1;\kappa\smallsetminus c)}.
\]
A \emph{Demazure flag} is a filtration by graded \(\sP\)-submodules with
quotients \(D_c(\theta)\), \(c>0\), up to grading shifts.

\subsection{The dominance filtration}\label{ssec:domfilt}

At a point \(x\), write \(R_x=\PPB_x\) and
\(U_\kappa=\Hom_{\fS_n}(S^\kappa,R_x)\). At a fixed point with larger
partition \(\tau\), the graded dimension of \(U_\kappa\) is \(\tK_{\kappa\tau}\).
In \(W=W_x=\bigoplus_\kappa S_\kappa(V)\otimes U_\kappa\), let \(W_{\ge\kappa}\)
and \(W_{>\kappa}\) be the sums of the indicated isotypic components.
The bundles \(\WW_{\ge\kappa}=\bW_n(\PPB_{\ge\kappa})\) are defined by the
corresponding \(\fS_n\)-isotypic sums in \(\PPB\).

For a \(\sP\)-submodule \(M\subset W\) put
\(F_{\ge\kappa}M=M\cap W_{\ge\kappa}\) and
\(\operatorname{gr}_\kappa M=F_{\ge\kappa}M/F_{>\kappa}M\), which embeds
into \(W_{\ge\kappa}/W_{>\kappa}=S_\kappa(V)\otimes U_\kappa\) as a
\(\sP\)-submodule. By the multiplicity-free decomposition for the reductive Levi,
\[
 \operatorname{gr}_\kappa M=\bigoplus_\mu S_\kappa(V)[\mu]\otimes
 U_{\kappa,\mu}\qquad(U_{\kappa,\mu}\subset U_\kappa),
\]
over the \(\mu\) such that \(\kappa/\mu\) is a horizontal strip.

\begin{lemma}[Pieri and dominance]\label{lem:pieridom}
Let \(\rho\vdash n-1\) have part sizes \(c_1>\dots>c_p\), and \(c_{p+1}=0\).
Then \(V\otimes S_\rho(V)=\bigoplus_lS_{\rho^{(c_l)}}(V)\) with
\(\rho^{(c_1)}\rhd\dots\rhd\rho^{(c_{p+1})}\). For every \(l\),
\begin{equation}\label{eq:pieriD}
 \big(\ell\otimes S_\rho(V)\big)\cap\bigoplus_{i\le l}S_{\rho^{(c_i)}}(V)
 =\ell\otimes D_{c_l}(\rho),\qquad
 \ell\otimes\big(D_{c_l}(\rho)/D_{c_l^+}(\rho)\big)\cong D_{c_l+1}(\rho^{(c_l)}),
\end{equation}
where the isomorphism is induced by the projection to \(S_{\rho^{(c_l)}}(V)\).
\end{lemma}

\begin{proof}
The decomposition is Pieri's rule \cite[I.(5.16)]{Mac}, and adding to a longer row gives a more
dominant partition. The generator \(e_1\otimes v_{(c)}\) of
\(\ell\otimes D_c(\rho)\), where \(\ell=\CC e_1\), has weight a permutation of
\(\rho^{(c)}\). It therefore lies in \(\bigoplus_{d\ge c}S_{\rho^{(d)}}(V)\),
as does its span under \(\sP\).

The projection of \(e_1\otimes v_{(c)}\) to \(S_{\rho^{(c)}}(V)\) is nonzero.
Indeed, let \(r\) be the row of the added box and realize the Schur modules
as Cartan components in the tensor products of exterior powers for their
columns. Wedging into column \(c+1\) and projecting to the new Cartan component
sends \(e_r\otimes v_{\rho}\) to a nonzero highest weight vector of
\(S_{\rho^{(c)}}(V)\). Permuting the basis to move \(e_r\) to \(e_1\) in the
order \((e_r,e_1,\ldots,e_{r-1},e_{r+1},\ldots)\) gives the claim.

Thus the projection to \(S_{\rho^{(c)}}(V)\) maps \(\ell\otimes D_c(\rho)\)
onto \(D_{c+1}(\rho^{(c)})\) and kills \(\ell\otimes D_{c^+}(\rho)\).
The induced map on the quotient is an isomorphism by \eqref{eq:pieriDchar}.
For nonzero \(z\in\ell\otimes S_\rho(V)\), take the largest \(d\) with
\(z\in\ell\otimes D_d(\rho)\). Its projection to \(S_{\rho^{(d)}}(V)\) is then
nonzero, so if \(z\in\bigoplus_{i\le l}S_{\rho^{(c_i)}}(V)\) we have
\(d\ge c_l\), proving the reverse inclusion.
\end{proof}

So at a point of \(P_1\smallsetminus E\), where the fiber of \(\MM\subset\WW\)
is \(\ell\otimes V^{\otimes(n-1)}\subset V^{\otimes n}\), the filtration
\(F_{\ge\kappa}\) has quotients
\(\operatorname{gr}_\kappa=\bigoplus_cD_c(\kappa)\otimes S^{\kappa-b_c}\),
where \(b_c\) is the last box of the last row of length \(c\) of \(\kappa\);
in particular \(U_{\kappa,\mu}\) depends only on \(c(\mu)\), and vanishes if
\(c(\mu)=0\).

\begin{definition}\label{def:DF}
We say that (DF) holds at a point \(x\) of \(P_1\) if for every \(\kappa\)
the map of vector bundles \(\MM\to\WW/\WW_{\ge\kappa}\) has constant rank
near \(x\); equivalently, \(\dim(M_x\cap W_{\ge\kappa})\) equals its generic
value, or \(\WW/(\MM+\WW_{\ge\kappa})\) is locally free near \(x\).
\end{definition}

For the last \(\kappa\), \(\WW_{\ge\kappa}=\WW\) and the condition is empty.
The same condition with \(\WW_{\ge\kappa}\) replaced by \(0\) is (A), which
is proved (Theorem~\ref{thm:main}).

\begin{theorem}\label{thm:DF}
If (DF) holds at the fixed point \(\Lambda\), then \(M_\Lambda\) has a
Demazure flag. More precisely, for every \(\kappa\),
\[
 \operatorname{gr}_\kappa M_\Lambda\ \cong\ \bigoplus_cD_c(\kappa)\otimes
 F_{\kappa,c},\qquad U_\kappa=\bigoplus_cF_{\kappa,c},
\]
over the part sizes \(c\) of \(\kappa\), where the \(F_{\kappa,c}\) are
\(T\)-stable subspaces of \(U_\kappa\) with graded dimensions
\(\tK_{(c-1;\kappa\smallsetminus c),\Lambda}\). The spaces
\(U^{(c)}=\bigoplus_{c'\le c}F_{\kappa,c'}\), for \(c=0\) and the part sizes of
\(\kappa\), form an increasing chain with \(U^{(0)}=0\), and
\(\operatorname{gr}_\kappa M_\Lambda=\bigoplus_\mu S_\kappa(V)[\mu]\otimes U^{(c(\mu))}\).
\end{theorem}

\begin{proof}
By (DF) the kernels \(\MM_{\ge\kappa}\) of \(\MM\to\WW/\WW_{\ge\kappa}\) are
subbundles of \(\MM\) with fibers \(M_\Lambda\cap W_{\ge\kappa}\) at
\(\Lambda\), and the maps \(\MM_{\ge\kappa}\to\WW_{\ge\kappa}/\WW_{>\kappa}
=S_\kappa(V)\otimes\mathcal U_\kappa\), with
\(\mathcal U_\kappa=\Hom_{\fS_n}(S^\kappa,\PPB)\), have constant rank, so
their images \(\mathcal G_\kappa\) are subbundles with fibers
\(\operatorname{gr}_\kappa M_x\). They are stable under \(\sP\), hence of
the form \(\bigoplus_\mu S_\kappa(V)[\mu]\otimes\mathcal U_{\kappa,\mu}\) with
subbundles \(\mathcal U_{\kappa,\mu}\subset\mathcal U_\kappa\). A subbundle is
determined by its restriction to a dense open set. So the relations that
hold outside \(E\) by Lemma~\ref{lem:pieridom} hold everywhere:
\(\mathcal U_{\kappa,\mu}\) depends only on \(c(\mu)\), it vanishes for
\(c(\mu)=0\), and \(\mathcal U_{\kappa,\mu}\subset\mathcal U_{\kappa,\mu'}\)
if \(c(\mu)\le c(\mu')\); and \(\mathcal U_{\kappa,\mu}=\mathcal U_\kappa\)
when \(c(\mu)\) is the largest part. At \(\Lambda\) this gives an
increasing chain of \(T\)-stable subspaces \(U^{(c)}\) of \(U_\kappa\),
ending with \(U_\kappa\), such that \(U_{\kappa,\mu}=U^{(c(\mu))}\). Choosing
\(T\)-stable complements \(F_{\kappa,c}\) of \(U^{(c')}\) in \(U^{(c)}\),
where \(c'\) is the next smaller part size, we get
\(\operatorname{gr}_\kappa M_\Lambda=\bigoplus_cD_c(\kappa)\otimes
F_{\kappa,c}\), because \(S_\kappa(V)[\mu]\subset D_c(\kappa)\) exactly for
\(c\le c(\mu)\). Refining the dominance filtration by these summands gives
a Demazure flag. Theorem~\ref{thm:main}(2) and
\(\ch D_c(\kappa)=y\,s_{(c-1;\kappa\smallsetminus c)}\) identify the graded
multiplicities by comparison in Lapointe's Schur basis.
\end{proof}

\begin{corollary}\label{cor:DFformula}
Assume (DF) at \(\Lambda=(\nu\subset\tau)\). For consecutive sizes
\(c'<c\) in the flag of \(U_\kappa\) from Theorem~\ref{thm:DF}, including
the initial term \(U^{(0)}=0\), we have
\[
 \tK_{(c-1;\kappa\smallsetminus c),\Lambda}
 =\operatorname{grdim}\big(U^{(c)}/U^{(c')}\big).
\]
In particular \(K_{\Omega\Lambda},\tK_{\Omega\Lambda}\in\NN[q,t]\).
\end{corollary}

\begin{proof}
The quotient has the character of \(F_{\kappa,c}\) in
Theorem~\ref{thm:DF}. It is a graded subquotient of \(U_\kappa\), so its
bidegrees occur in \(R_\tau\). The ring \(R_\tau\) is apolar to the alternant
\(\Delta_\tau\) \cite[Prop.~3.7.3]{Hai}, whose \(y\)-degree is \(n(\tau)\)
\cite[\S2.2]{Hai} (Haiman's diagrams are transposed relative to ours). Thus the exponents of \(t\)
in \(\tK_{\Omega\Lambda}\) lie in \([0,n(\tau)]\), and reversing \(t\)
gives the claimed positivity of \(K_{\Omega\Lambda}\).
\end{proof}

\medskip
\noindent\emph{The \((3,1)\)-multiplicities in the two-corner example.}
For \(\Lambda=((2,1)\subset(2,2))\) as in Figure~\ref{fig:two-corner}, the
part sizes of \((3,1)\) give the two coefficients
\[
 \tK_{(0;(3)),\Lambda}=qt,\qquad
 \tK_{(2;(1)),\Lambda}=q+t.
\]
To see the first, use the weight with one marked color. Its coefficient
space is the image of the transfer \(\Xi'_4\). The \(L(1,(3))\)-multiplicity
comes from the \(\fS_3\)-invariant line spanned by \(1\) in \(R_{(2,1)}\),
which transfers to \(x_4y_4\) of weight \(qt\). This type occurs once in
\(D_1(3,1)\), and \(D_3(3,1)\) starts at marked weight three. By branching
the only other possible shape is \((4)\), whose Demazure module is
\(D_4(4)=\ell^4\). Comparing characters gives the first coefficient.
The two coefficients sum to the ordinary \(\tK_{(3,1),(2,2)}\) by
Lapointe's sum rule \cite[Prop.~37]{Lap}. In \(R_{(2,2)}\) the
\(\fS_3\)-invariants have basis \(1,x_4,y_4,x_4y_4\), since the apolar
operator \(\partial_{x_4}\partial_{y_4}\) takes the alternant for
\((2,2)\) to a nonzero multiple of that for \((2,1)\), and these
invariants in the regular representation have dimension four.
By the branching rule their positive-degree part is the
\((3,1)\)-multiplicity space, of character \(q+t+qt\).
These values agree with Lapointe's table \cite[Example~29]{Lap}, by
\cite[Thm.~34(2)]{Lap} and the normalization \(\tK=t^{n(\tau)}K(q,t^{-1})\).
Expanding \(y\,\tF_\Lambda\) from the running example after
Lemma~\ref{lem:raising-id} in the characters \(\ch D_c(\theta)\) gives all the
multiplicities, listed in Table~\ref{tab:running}.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{c|ccccccc}
\(\theta\)&\Yd{4}{1}&\Yd{3,1}{2}&\Yd{3,1}{1}&\Yd{2,2}{2}&\Yd{2,1,1}{3}&\Yd{2,1,1}{1}&\Yd{1,1,1,1}{4}\\
\(c\)&\(4\)&\(1\)&\(3\)&\(2\)&\(1\)&\(2\)&\(1\)\\
\(\Omega=(c-1;\theta\smallsetminus c)\)&\((3;\varnothing)\)&\((0;3)\)&\((2;1)\)&\((1;2)\)&\((0;21)\)&\((1;11)\)&\((0;111)\)\\\hline
\(\tK_{\Omega\Lambda}\)&\(1\)&\(qt\)&\(q+t\)&\(q^2+t^2\)&\(qt(q+t)\)&\(qt\)&\(q^2t^2\)
\end{tabular}
\caption{The graded multiplicities of the parabolic Demazure modules
\(D_c(\theta)\) in \(M_\Lambda\) for \(\Lambda=((2,1)\subset(2,2))\). The shaded row of
\(\theta\) is a row of length \(c\), deleted in \(\theta\smallsetminus c\). Summing
over \(c\) gives the modified Kostka--Macdonald coefficients
\(\tK_{\theta,(2,2)}\), as in \cite[Prop.~37]{Lap}.}
\label{tab:running}
\end{table}

\begin{lemma}\label{lem:isoimage}
Let \(W=\bigoplus_\kappa S_\kappa(V)\otimes U_\kappa\) be a polynomial
\(GL(V)\)-module of degree \(n\), \(M\subset W\) a \(\sP\)-submodule, and
\(\operatorname{gr}_\kappa M=\bigoplus_\mu S_\kappa(V)[\mu]\otimes U_{\kappa,\mu}\). For a
part size \(c\) of \(\kappa\), the type \((c,\kappa\smallsetminus c)\) occurs once in
\(S_\kappa(V)\), and the image of the isotypic projection
\(p_{\kappa,c}\colon H_{c,\kappa\smallsetminus c}(M)\to H_{c,\kappa\smallsetminus c}
(S_\kappa(V)\otimes U_\kappa)=U_\kappa\) is \(U_{\kappa,\kappa\smallsetminus c}\).
\end{lemma}

\begin{proof}
If \(S_{\kappa''}(V)\) contains this type, it has weight
\((c,\kappa\smallsetminus c)\), whose dominant rearrangement is \(\kappa\).
Thus \(\kappa''\trianglerighteq\kappa\), and \(\kappa''\ge\kappa\). So
\(H_{c,\kappa\smallsetminus c}(M)=H_{c,\kappa\smallsetminus c}(M\cap W_{\ge\kappa})\), and
its image in \(H_{c,\kappa\smallsetminus c}(\operatorname{gr}_\kappa M)=
U_{\kappa,\kappa\smallsetminus c}\) is everything, as \(\sL\) is reductive. This image is
the image of \(p_{\kappa,c}\).
\end{proof}

\begin{corollary}\label{cor:DFfixed}
If (DF) holds at all fixed points of \(P_1\), it holds at every point.
\end{corollary}

\begin{proof}
The locus where (DF) fails is closed, being defined by rank conditions on maps of
vector bundles (\(\MM\) is a subbundle by Theorem~\ref{thm:main}), and
\(T\)-stable. Apply Lemma~\ref{lem:fixedpts}.
\end{proof}

For \(\kappa\vdash n\) and a part size \(c\) of \(\kappa\), let
\(\mathcal H_{c,\kappa\smallsetminus c}(\MM)=\Hom_\sL(L(c,\kappa\smallsetminus c),\MM)\), a
vector bundle, since the reductive group \(\sL\) acts on the fibers of \(\MM\), and let
\(p_{\kappa,c}\colon\mathcal H_{c,\kappa\smallsetminus c}(\MM)\to\mathcal U_\kappa\) be the
isotypic projection of Lemma~\ref{lem:isoimage}.

\begin{proposition}[Rank criterion]\label{prop:criterion}
Let \(x\in P_1\). If the rank of \(p_{\kappa,c}\) at \(x\) equals its generic rank for all
\(\kappa\) and \(c\), then (DF) holds at \(x\).
\end{proposition}

\begin{proof}
Write \(\operatorname{gr}_\kappa M_x=\bigoplus_\mu S_\kappa(V)[\mu]\otimes U_{\kappa,\mu}\). By
Lemma~\ref{lem:isoimage}, \(U_{\kappa,\kappa\smallsetminus c}\) is the image of \(p_{\kappa,c}\)
at \(x\). Let \(\kappa/\mu\) be a horizontal strip with \(c=c(\mu)>0\). Then
\(S_\kappa(V)[\mu]\) lies in \(D_c(\kappa)\), the \(\sP\)-module generated by
\(S_\kappa(V)[\kappa\smallsetminus c]\). As \(\operatorname{gr}_\kappa M_x\) is a
\(\sP\)-submodule of \(S_\kappa(V)\otimes U_\kappa\), it follows that
\(U_{\kappa,\kappa\smallsetminus c}\subset U_{\kappa,\mu}\). Hence
\[
 \dim\operatorname{gr}_\kappa M_x\ \ge\ \sum_{\mu:\ c(\mu)>0}\dim S_\kappa(V)[\mu]\cdot
 \rk p_{\kappa,c(\mu)}(x) .
\]
Outside \(E\) this is an equality, by the description of the fiber after
Lemma~\ref{lem:pieridom}. So under the hypothesis \(\dim\operatorname{gr}_\kappa M_x\) is at
least its generic value, for every \(\kappa\). The sum of these dimensions over \(\kappa\)
is \(\dim M_x\), which is constant by (A). So each \(\dim\operatorname{gr}_\kappa M_x\), and
with it each \(\dim(M_x\cap W_{x,\ge\kappa})\), takes its generic value.
\end{proof}

\section{A Pieri lemma modulo a submodule}\label{sec:pieri}
Let \(W\) be a polynomial \(GL(V)\)-module of degree \(m\). Write
\(W=\bigoplus_\rho S_\rho(V)\otimes U_\rho\), with \(U_\rho=\Hom_{GL(V)}(S_\rho(V),W)\). We say that a
\(\sP\)-submodule \(M\subset W\) has the \emph{structure of (DF)} if for every \(\rho\)
there is an increasing chain of subspaces \(U^{(c)}_\rho=U^{(c)}_\rho(M)\) of \(U_\rho\), indexed by \(c=0\)
and the part sizes \(c\) of \(\rho\), with \(U^{(0)}_\rho=0\), such that
\(\operatorname{gr}_\rho M=\bigoplus_\mu S_\rho(V)[\mu]\otimes U^{(c(\mu))}_\rho\). By the
proof of Theorem~\ref{thm:DF}, this is the case for \(M_x\subset W_x\) at every point
\(x\) where (DF) holds.

Let \(\theta\vdash m+1\). The partitions \(\rho\subset\theta\) of \(m\) are the
\(\theta^{\downarrow d}\) for the part sizes \(d\) of \(\theta\), and
\(\theta=(\theta^{\downarrow d})^{(d-1)}\). They decrease in the dominance order as \(d\)
increases. By Pieri's rule the multiplicity space of \(S_\theta(V)\) in \(V\otimes W\) is
\(U'_\theta=\bigoplus_dU_{\theta^{\downarrow d}}\). For a part size \(c\) of \(\theta\) put
\(U'_{\theta,\le c}=\bigoplus_{d\le c}U_{\theta^{\downarrow d}}\); these are the steps of the
filtration of \(U'_\theta\) by the order of the \(\rho\). For \(M\) with the structure of (DF)
put
\[
 c_\theta(M)=\sum_d\dim U^{(d-1)}_{\theta^{\downarrow d}},\qquad
 c_0(M)=\sum_\theta\dim S_\theta(V)\,c_\theta(M),\qquad K_0=GL(V)\cdot(\ell\otimes M)\subset
 V\otimes W,
\]
and write \(K_0=\bigoplus_\theta S_\theta(V)\otimes K_{0,\theta}\) with
\(K_{0,\theta}\subset U'_\theta\).

The Levi type \(L(c,\theta\smallsetminus c)\) occurs once in \(S_\theta(V)\). So for
\(h\in H_{c-1,\theta\smallsetminus c}(W)\) the \(S_\theta(V)\)-component of
\(e_1\otimes h\colon L(c,\theta\smallsetminus c)\to V\otimes W\) is given by a vector
\(k_c(h)\in U'_\theta\). This defines a linear map
\(k_c\colon H_{c-1,\theta\smallsetminus c}(W)\to U'_\theta\), and
\(k_c\big(H_{c-1,\theta\smallsetminus c}(M)\big)\subset K_{0,\theta}\).

\begin{lemma}[Pieri modulo \(M\)]\label{lem:pierimod}
Let \(M\subset W\) have the structure of (DF), let \(\theta\vdash m+1\), and let \(c\) be a
part size of \(\theta\).
\begin{enumerate}
\item On the summand \(H_{c-1,\theta\smallsetminus c}(S_\rho(V))\otimes U_\rho\) of
\(H_{c-1,\theta\smallsetminus c}(W)\), the map \(k_c\) is an isomorphism onto \(U_\rho\) if
\(\rho=\theta^{\downarrow d}\) with \(d\le c\), and it is zero otherwise. So \(k_c\) maps
onto \(U'_{\theta,\le c}\). For \(\rho=\theta^{\downarrow d}\) with \(d\le c\), the
multiplicity space of \(S_\rho(V)[\theta\smallsetminus c]\) in \(\operatorname{gr}_\rho M\)
is \(U^{(d-1)}_\rho\).
\item \(K_{0,\theta}=k_{\theta_1}\big(H_{\theta_1-1,\theta\smallsetminus\theta_1}(M)\big)\) and
\(\dim K_{0,\theta}\ge c_\theta(M)\). So \(\dim K_0\ge c_0(M)\).
\item If \(\dim K_{0,\theta}=c_\theta(M)\), then
\(K_{0,\theta}\cap U'_{\theta,\le c}=k_c\big(H_{c-1,\theta\smallsetminus c}(M)\big)\), the image
of this space in \(U_{\theta^{\downarrow c}}\) is \(U^{(c-1)}_{\theta^{\downarrow c}}\), and the
kernel of \(k_c\) on \(H_{c-1,\theta\smallsetminus c}(M)\) has the filtration induced by the
submodules \(M\cap W_{\ge\rho}\). Its quotients are exactly the spaces
\(U^{(c(\theta\smallsetminus c))}_\rho\) of the chains of \(M\), over the \(\rho\not\subset\theta\)
such that \(\rho/(\theta\smallsetminus c)\) is a horizontal strip.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The space \(H_{c-1,\theta\smallsetminus c}(S_\rho(V))\) is a line if
\(\rho/(\theta\smallsetminus c)\) is a horizontal strip, and it is zero otherwise; and
\(\ell\otimes S_\rho(V)\) has a component of type \(\theta\) only if \(\rho\subset\theta\). The
skew diagram \(\theta/(\theta\smallsetminus c)\) consists of the lowest boxes of the
columns \(1,\dots,c\), and \(\theta^{\downarrow d}\) is \(\theta\) without the lowest box of
the column \(d\). So \(\theta\smallsetminus c\subset\theta^{\downarrow d}\) exactly when
\(d\le c\). Let then \(\rho=\theta^{\downarrow d}\). The horizontal strip
\(\rho/(\theta\smallsetminus c)\) meets the columns \(1,\dots,d-1\) and omits the column
\(d\), and \(d-1\) is a part size of \(\rho\) or zero. So \(c(\theta\smallsetminus c)=d-1\)
in \(\rho\): the component \(S_\rho(V)[\theta\smallsetminus c]\) lies in \(D_{d-1}(\rho)\)
and meets the next module of the chain trivially, and its multiplicity space in
\(\operatorname{gr}_\rho M\) is \(U^{(d-1)}_\rho\). By Lemma~\ref{lem:pieridom}, the
projection of \(\ell\otimes S_\rho(V)\) to \(S_{\rho^{(d-1)}}(V)=S_\theta(V)\) is injective on
\(\ell\otimes S_\rho(V)[\theta\smallsetminus c]\).

(2) Since \(K_0\) is a \(GL(V)\)-module, \(K_{0,\theta}\) is the smallest subspace \(K\) of
\(U'_\theta\) such that the \(\theta\)-component \(Q\) of \(\ell\otimes M\) lies in
\(S_\theta(V)\otimes K\). Now \(Q=\bigoplus_\mu S_\theta(V)[\mu]\otimes Q_\mu\) is a
\(\sP\)-module, and the \(\sP\)-module generated by any \(S_\theta(V)[\mu]\) contains
\(S_\theta(V)[\theta\smallsetminus\theta_1]\) (the paragraph on the radical in
Section~\ref{sec:pmod}). So
\(Q_\mu\subset Q_{\theta\smallsetminus\theta_1}\) for all \(\mu\), and
\(K_{0,\theta}=Q_{\theta\smallsetminus\theta_1}=k_{\theta_1}\big(H_{\theta_1-1,
\theta\smallsetminus\theta_1}(M)\big)\).

The submodules \(M\cap W_{\ge\rho}\) filter \(H_{c-1,\theta\smallsetminus c}(M)\). The
quotients are the multiplicity spaces \(U^{(c(\theta\smallsetminus c))}_\rho\) of
\(S_\rho(V)[\theta\smallsetminus c]\) in \(\operatorname{gr}_\rho M\), over the \(\rho\) such
that \(\rho/(\theta\smallsetminus c)\) is a horizontal strip. The map \(k_c\) takes the step of
\(\rho\) into \(\bigoplus_{\rho'\ge\rho}U_{\rho'}\), the sum over the \(\rho'\subset\theta\),
and by (1) its component in \(U_\rho\) is a nonzero multiple of the leading coefficient.
So for every \(d\le c\) the image of
\(k_c\big(H_{c-1,\theta\smallsetminus c}(M)\big)\cap U'_{\theta,\le d}\) in
\(U_{\theta^{\downarrow d}}\) contains \(U^{(d-1)}_{\theta^{\downarrow d}}\). For
\(c=\theta_1\) this gives the inequality.

(3) Under the hypothesis the image of \(K_{0,\theta}\cap U'_{\theta,\le d}\) in
\(U_{\theta^{\downarrow d}}\) is \(U^{(d-1)}_{\theta^{\downarrow d}}\) for every \(d\). By the
last paragraph, the subspace \(k_c\big(H_{c-1,\theta\smallsetminus c}(M)\big)\) of
\(K_{0,\theta}\cap U'_{\theta,\le c}\) has the same images for \(d\le c\), so the two spaces
are equal. Let \(N\) be the kernel of \(k_c\) on \(H_{c-1,\theta\smallsetminus c}(M)\). Each graded
piece of \(N\) for the filtration by the \(M\cap W_{\ge\rho}\) injects into
\(U^{(c(\theta\smallsetminus c))}_\rho\). It is zero if \(\rho\subset\theta\), since by (1)
\(k_c\) multiplies the leading coefficient by a nonzero scalar. Moreover
\(\dim N=\dim H_{c-1,\theta\smallsetminus c}(M)-\sum_{d\le c}\dim U^{(d-1)}_{\theta^{\downarrow d}}\),
which is the sum of the dimensions of the spaces \(U^{(c(\theta\smallsetminus c))}_\rho\) over
the \(\rho\not\subset\theta\). So these injections are bijections.
\end{proof}

\section{Flags along the fibers of \texorpdfstring{\(g\)}{g}}\label{sec:flagsPsi}
In this section \(m\ge1\), \(\nu\vdash m\) is a partition with \(r\ge1\) corners, and
\(\Psi=\Psi_\nu\cong\PP^{r-1}\) is the fiber of \(\PFH_{m,m-1}\to\Hilb_m\) over
\(I_\nu\), the projective space of lines in the socle of \(\CC[x,y]/I_\nu\) at the
origin. Its fixed points are the \(\Lambda_c=(\nu-c\subset\nu)\), \(c\) a corner of
\(\nu\). By Theorem~\ref{thm:main}, \(\MM=\MM_{(m)}\) is a subbundle of \(\WW\). Along
\(\Psi\) the bundle \(\WW\) is the constant bundle \(W_\nu\otimes\OO_\Psi\), and the
multiplicity spaces \(U_\rho=\Hom_{\fS_m}(S^\rho,R_\nu)\), \(\rho\vdash m\), are
constant. We identify \(\Psi\) with the fiber \(\alpha^{-1}(u)\),
\(u=(I_\nu,0)\), and use the notation \(\Theta\), \(\mathfrak T\) of
Section~\ref{sec:split} on it.

\emph{Standing assumption:} (DF) holds at the fixed points \(\Lambda_c\) of \(\Psi\).
The locus where (DF) fails is closed and \(T\)-invariant, and its intersection with
the projective \(T\)-variety \(\Psi\) contains no fixed point, so it is empty. Hence
(DF) holds on an open set \(D^{\rm DF}\supset\Psi\), which also contains the complement of
\(E_{(m)}\) (where (DF) holds by Lemma~\ref{lem:pieridom}). By the proof of
Theorem~\ref{thm:DF}, for every \(\rho\vdash m\) and every part size \(c\) of \(\rho\)
there is a \(T\)-equivariant subbundle
\(\mathcal U^{(c)}_\rho\subset\mathcal U_\rho|_{D^{\rm DF}}\),
increasing in \(c\), with \(\mathcal U^{(0)}_\rho=0\) and
\(\mathcal U^{(\rho_1)}_\rho=\mathcal U_\rho|_{D^{\rm DF}}\), such that
\[
 \operatorname{gr}_\rho M_x=\bigoplus_\mu S_\rho(V)[\mu]\otimes\mathcal U^{(c(\mu))}_{\rho,x}
 \qquad(x\in D^{\rm DF}).
\]
So \(M_x\) has the structure of (DF) for \(x\in D^{\rm DF}\), with chains \(\mathcal
U^{(c)}_{\rho,x}\) of the generic dimensions.

\subsection{Transpose duality}\label{ssec:transpose}

Multiplication followed by projection to the sign summand is a perfect
pairing \(\PPB\otimes\PPB\to\PPB^\eps\cong\OO(1)\) (Section~\ref{sec:link}). Since \(S^{\rho'}\cong S^\rho\otimes
\operatorname{sgn}\), it induces perfect pairings
\(\mathcal U_\rho\otimes\mathcal U_{\rho'}\to\PPB^\eps\).

\begin{proposition}[Transpose duality]\label{prop:transpose}
For a part size \(c\) of \(\rho\), or \(c=0\), let
\(c^*=\#\{i:\rho_i>c\}\). On \(D^{\rm DF}\) the annihilator of
\(\mathcal U^{(c)}_\rho\) is \(\mathcal U^{(c^*)}_{\rho'}\).
\end{proposition}

\begin{proof}
Both sides are subbundles, so it suffices to compare them where \(I_m\)
has distinct points. Let \(G\) permute these points. Its action on their
orderings commutes with the action of \(\fS_m\) on positions and acts on
\(\PPB^\eps_x\) by the sign character. The fiber \(\PPB_x\) is the regular
representation, on which \(G\) and \(\fS_m\) act on the two sides, so
\(\mathcal U_{\rho,x}\cong S^\rho\) as a \(G\)-module. The description of the
generic fiber after Lemma~\ref{lem:pieridom} is equivariant for the stabilizer
\(G_p\cong\fS_{m-1}\) of the mark, and the restriction of \(S^\rho\) to \(G_p\) is
multiplicity-free. So \(\mathcal U^{(c)}_{\rho,x}\) is the sum of the branching
components \(S^{\rho^{\downarrow d}}\) for \(d\le c\).
The pairing matches each such component with the component of transpose
shape. For \(r(d)=\#\{i:\rho_i\ge d\}\), the box removed from \(\rho\)
is \((r(d),d)\), so \((\rho^{\downarrow d})'=(\rho')^{\downarrow r(d)}\).
The annihilator consists of the components with \(d>c\), precisely the
components of \(\mathcal U^{(c^*)}_{\rho',x}\) (Figure~\ref{fig:transpose}).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=.5cm,y=.5cm]
  \begin{scope}
    \fill[blue!25] (2,0) rectangle (3,-1); \fill[orange!35] (1,-1) rectangle (2,-2);
    \foreach \l [count=\i] in {3,2} {\foreach \j in {1,...,\l} {\draw (\j-1,-\i+1) rectangle (\j,-\i);}}
    \node[right] at (3.1,-0.5) {\(d=3,\ r(3)=1\)};
    \node[right] at (2.1,-1.5) {\(d=2,\ r(2)=2\)};
    \node at (1.5,-3.0) {\(\rho=(3,2)\)};
  \end{scope}
  \begin{scope}[xshift=7cm]
    \fill[blue!25] (0,-2) rectangle (1,-3); \fill[orange!35] (1,-1) rectangle (2,-2);
    \foreach \l [count=\i] in {2,2,1} {\foreach \j in {1,...,\l} {\draw (\j-1,-\i+1) rectangle (\j,-\i);}}
    \node[right] at (1.1,-2.5) {column \(1=r(3)\)};
    \node[right] at (2.1,-1.5) {column \(2=r(2)\)};
    \node at (1,-4.0) {\(\rho'=(2,2,1)\)};
  \end{scope}
\end{tikzpicture}
\caption{The removable boxes of \(\rho=(3,2)\) and of \(\rho'\). The removable box
of \(\rho\) in column \(d\) lies in row \(r(d)=\#\{i:\rho_i\ge d\}\), and its
transpose is the removable box of \(\rho'\) in column \(r(d)\); hence
\((\rho^{\downarrow d})'=(\rho')^{\downarrow r(d)}\). For \(c=2\) we have
\(c^*=1\): \(\mathcal U^{(2)}_\rho\) is spanned generically by the component with
\(d=2\), and its annihilator \(\mathcal U^{(1)}_{\rho'}\) by the transpose of the
component with \(d=3\).}
\label{fig:transpose}
\end{figure}

\begin{lemma}\label{lem:Uimage}
For \(\rho\vdash m\) and a part size \(c\) of \(\rho\), the isotypic projection
\(p_{\rho,c}\colon\mathcal H_{c,\rho\smallsetminus c}(\MM)\to\mathcal U_\rho\) has constant
rank on \(D^{\rm DF}\), and its image is \(\mathcal U^{(c)}_\rho\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:isoimage}, the image of \(p_{\rho,c}\) at \(x\in D^{\rm DF}\) is the space
\(U_{\rho,\rho\smallsetminus c}\) of \(\operatorname{gr}_\rho M_x\), which is
\(\mathcal U^{(c)}_{\rho,x}\) because \(c(\rho\smallsetminus c)=c\), of the generic dimension.
\end{proof}

\subsection{The flags lie in the additive category of the tilting bundle}

\begin{proposition}\label{prop:threeE}
Let \(Y_u=\alpha^{-1}(\Spec\OO_{U,u})\). Then \(\MM\) lies in
\(\operatorname{add}(\mathfrak T^\vee)\) on \(Y_u\).
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:loosen}(2), the bundles \(\mathcal A_K\) lie in
\(\operatorname{add}(\mathfrak T)\) on \(Y_u\). By Lemma~\ref{lem:Adual},
\(\MM_{|K|}\cong\mathcal A_K^\vee\otimes\OO(1)\), and \(\OO(1)\), pulled back from
\(\Hilb_m\), is trivial on \(Y_u\). By the weight decomposition in
Section~\ref{sec:setting},
\(\MM=\bigoplus_j\ell^j\otimes\bW'_{m-j}(\MM_j)\), and \(\bW'_{m-j}(\MM_j)\) is a direct
summand of \(V'^{\otimes(m-j)}\otimes\MM_j\). So \(\MM\in\operatorname{add}(\mathfrak
T^\vee)\) on \(Y_u\).
\end{proof}

The flag pieces themselves lie in \(\operatorname{add}(\mathfrak T^\vee)\).
The proof uses the tilting criterion of \cite{GKSX}, as in the proof of
Theorem~\ref{thm:loosen}(2), an induction down the dominance order, and the
transpose duality. Let \(u=(I_\nu,0)\in U\), and let \(Y_u=\alpha^{-1}(\Spec
\OO_{U,u})\), with \(\alpha\colon\PFH_{m,m-1}\to U\), \(\tilde\Theta\) and
\(\mathfrak T=\bigoplus_a\Lambda^a\tilde\Theta\) as in Section~\ref{sec:split}.
Since \(Y_u\) is proper over an affine scheme, \(H^i(Y_u,F)\) is the stalk of
\(R^i\alpha_*F\) at \(u\).

\begin{lemma}\label{lem:Tvanish}
For all \(a,b\) and \(i\ge1\),
\(H^i(Y_u,(\Lambda^b\tilde\Theta)^\vee\otimes\Lambda^a\tilde\Theta)=0\) and
\(H^i(Y_u,(\Lambda^a\tilde\Theta)^\vee)=0\); and
\(H^i(Y_u,(\Lambda^b\tilde\Theta)^\vee\otimes(\Lambda^a\tilde\Theta)^\vee)=0\)
for \(i\ge2\).
\end{lemma}

\begin{proof}
Since \((\Lambda^a\Theta)^\vee\cong\Lambda^{r-1-a}\Theta(-1)\), the three bundles
restricted to \(\Phi=\alpha^{-1}(u)\), tensored with a symmetric power of the
conormal bundle, are of the form \(G(-1)\), \(G(-1)\) and \(G(-2)\) with \(G\) a
sum of \(0\)-regular bundles. These have no cohomology in the degrees \(i\ge1\),
\(i\ge1\) and \(i\ge2\) respectively. Conclude by the theorem on formal
functions, as in the proof of Lemma~\ref{lem:rigid}(1).
\end{proof}

\begin{theorem}\label{thm:addT}
Let \(\nu\vdash m\) have \(r\) corners, and assume (DF) at the fixed points
\((\nu-c\subset\nu)\) of \(\Psi=\Psi_\nu\). Then, over a neighborhood of
\(\Psi\), for every \(\rho\vdash m\) and every part size \(c\) of \(\rho\), the
flag piece \(\mathcal U^{(c)}_\rho\) lies in \(\operatorname{add}(\mathfrak
T^\vee)\) and \(\mathcal U_\rho/\mathcal U^{(c)}_\rho\) lies in
\(\operatorname{add}(\mathfrak T)\). In particular
\(\mathcal U^{(c)}_\rho|_\Psi\cong\bigoplus_a(\Lambda^a\Theta)^\vee\otimes Z_a\)
for some \(T\)-modules \(Z_a\).
\end{theorem}

\begin{proof}
Since \(\alpha\) is proper and the open set \(D^{\rm DF}\) of Section~\ref{sec:flagsPsi} contains
\(\Psi=\alpha^{-1}(u)\), it contains \(Y_u\). The bundles \(\mathcal U_\rho\) and \(\PPB^\eps\) are pulled
back from \(\Spec\OO_{U,u}\), so they are trivial on \(Y_u\).

For a flag piece \(\mathcal U\) consider the condition
\[
 (\mathrm V_{\mathcal U})\qquad H^i(Y_u,\mathcal U\otimes\Lambda^a\tilde\Theta)
 =0\ (i\ge1)\quad\text{and}\quad H^i(Y_u,\mathcal U\otimes(\Lambda^a\tilde
 \Theta)^\vee)=0\ (i\ge2),\qquad\text{for all }a .
\]
It is inherited by extensions. We show \((\mathrm V_{\mathcal U^{(c)}_\rho})\)
for all \((\rho,c)\) by descending induction on \(\rho\) in the total order.
Let \(\mathcal H=\mathcal H_{c,\rho\smallsetminus c}(\MM)\). By
Proposition~\ref{prop:threeE}, \(\MM\), and with it its direct summand
\(\mathcal H\otimes L(c,\rho\smallsetminus c)\), lies in
\(\operatorname{add}(\mathfrak T^\vee)\) on \(Y_u\); so \(\mathcal H\) satisfies
\((\mathrm V)\) by Lemma~\ref{lem:Tvanish}. By Lemma~\ref{lem:Uimage} there
is an exact sequence \(0\to\mathcal K\to\mathcal H\to\mathcal
U^{(c)}_\rho\to0\), with \(\mathcal K=\mathcal H_{c,\rho\smallsetminus
c}(\MM\cap\WW_{>\rho})\), since the type \((c,\rho\smallsetminus c)\) occurs
only in the \(S_{\rho'}(V)\) with \(\rho'\trianglerighteq\rho\). By (DF) the
bundle \(\MM\cap\WW_{>\rho}\) is filtered by the subbundles
\(\MM\cap\WW_{\ge\rho'}\), \(\rho'>\rho\), with quotients
\(\bigoplus_\mu S_{\rho'}(V)[\mu]\otimes\mathcal U^{(c(\mu))}_{\rho'}\). The
type \((c,\rho\smallsetminus c)\) occurs in \(S_{\rho'}(V)[\mu]\) only for
\(\mu=\rho\smallsetminus c\), once. So \(\mathcal K\) is filtered by flag pieces
of types \(\rho'>\rho\), and satisfies \((\mathrm V)\) by induction. The long
exact sequences give, for \(i\ge1\) and \(i\ge2\) respectively,
\begin{gather*}
 H^i(\mathcal H\otimes\Lambda^a\tilde\Theta)\to
 H^i(\mathcal U^{(c)}_\rho\otimes\Lambda^a\tilde\Theta)\to
 H^{i+1}(\mathcal K\otimes\Lambda^a\tilde\Theta),\\
 H^i(\mathcal H\otimes(\Lambda^a\tilde\Theta)^\vee)\to
 H^i(\mathcal U^{(c)}_\rho\otimes(\Lambda^a\tilde\Theta)^\vee)\to
 H^{i+1}(\mathcal K\otimes(\Lambda^a\tilde\Theta)^\vee),
\end{gather*}
whose outer terms vanish. This proves \((\mathrm V_{\mathcal U^{(c)}_\rho})\).

Now let \(G=(\mathcal U^{(c)}_\rho)^\vee\). By the tilting criterion
\cite[Thm.~4.1, Lemma~4.4]{GKSX}, \(G\in\operatorname{add}(\mathfrak T)\) if
\(\operatorname{Ext}^{>0}(G,\mathfrak T)=0=\operatorname{Ext}^{>0}(\mathfrak
T,G)\) on \(Y_u\). First, \(\operatorname{Ext}^i(G,\Lambda^a\tilde\Theta)=
H^i(\mathcal U^{(c)}_\rho\otimes\Lambda^a\tilde\Theta)=0\) for \(i\ge1\) by
\((\mathrm V_{\mathcal U^{(c)}_\rho})\). Second, by
Proposition~\ref{prop:transpose}, \(G\cong\mathcal U_{\rho'}/\mathcal
U^{(c^*)}_{\rho'}\) on \(Y_u\). Since \(\mathcal U_{\rho'}\) is trivial,
Lemma~\ref{lem:Tvanish} gives, for \(i\ge1\),
\[
 \operatorname{Ext}^i(\Lambda^a\tilde\Theta,G)=H^i\big((\Lambda^a\tilde
 \Theta)^\vee\otimes\mathcal U_{\rho'}/\mathcal U^{(c^*)}_{\rho'}\big)\cong
 H^{i+1}\big((\Lambda^a\tilde\Theta)^\vee\otimes\mathcal U^{(c^*)}_{\rho'}\big),
\]
which vanishes by \((\mathrm V_{\mathcal U^{(c^*)}_{\rho'}})\). So
\(G\in\operatorname{add}(\mathfrak T)\), that is, \(\mathcal U^{(c)}_\rho\in
\operatorname{add}(\mathfrak T^\vee)\). Applied to \((\rho',c^*)\), this gives
\(\mathcal U_\rho/\mathcal U^{(c)}_\rho\cong(\mathcal U^{(c^*)}_{\rho'})^\vee\in
\operatorname{add}(\mathfrak T)\). The statement on \(\Psi\) follows from
Lemma~\ref{lem:rigid}(2) and the Krull--Schmidt theorem on \(\Psi\); for \(r=2\),
\(\operatorname{add}(\mathfrak T^\vee)=\operatorname{add}(\OO\oplus\OO(-1))\).
\end{proof}

\medskip
\noindent\emph{The moving line in the two-corner example.}
For \(\nu=(2,1)\) in Figure~\ref{fig:two-corner}, the point
\(z=[\alpha:\beta]\in\Psi_\nu\) corresponds to the ideal
\(I_\nu+(\alpha x+\beta y)\subset\CC[x,y]\).
The classes \(x_3,y_3\) span the positive-degree \(\fS_2\)-invariants
in \(R_\nu\), as follows from the apolar alternant
\(\det(1,x_i,y_i)_{i=1}^3\) and the dimension three of the invariant
space. By branching this two-dimensional space identifies with
\(U_{(2,1)}\). With \(\alpha x+\beta y\) as a generator of \(\LL_1|_z\),
the transfer \(\Xi'_3\) sends \(1\) to \(\alpha x_3+\beta y_3\).
This computes the projection of the Levi type
\(L(1,(2))\) in Lemma~\ref{lem:Uimage}, so
\[
 \mathcal U^{(1)}_{(2,1),z}=\CC(\alpha x_3+\beta y_3).
\]
Thus \(\mathcal U^{(1)}_{(2,1)}|_{\Psi_\nu}\) is the tautological line
bundle \(\OO_{\PP^1}(-1)\), which is \(\Theta^\vee\) for \(r=2\), in accordance
with Theorem~\ref{thm:addT}. Its fibers at the two fixed points are the
coordinate axes.

\begin{lemma}\label{lem:conjcount}
For every \(x\in D^{\rm DF}\), \(c_0(M_x)=\dim(S^2V\otimes V^{\otimes(m-1)})\).
\end{lemma}

\begin{proof}
The flag ranks are constant on \(D^{\rm DF}\), so compute at a point outside
\(E_{(m)}\), where \(M_x=\ell\otimes W^-_x\) and \(W^-_x\cong V^{\otimes(m-1)}\).
By Lemma~\ref{lem:pieridom} and \eqref{eq:pieriD}, a copy of \(S_\sigma(V)\) in
\(W^-_x\) contributes one to \(c_\theta(M_x)\) for each chain
\(\sigma\subset\rho\subset\theta\) that adds the first box strictly left of the
second. Such chains correspond to horizontal strips \(\theta/\sigma\) of size two,
with the left box added first. By Pieri's rule \cite[I.(5.16)]{Mac} \(c_\theta(M_x)\) is the multiplicity
of \(S_\theta(V)\) in \(S^2V\otimes W^-_x\).
\end{proof}

\section{Modifications along the divisor}\label{sec:rfib}
In this section \(n\ge2\), \(\Lambda=(\nu\subset\tau)\) is a fixed point of
\(P_1=\PFH_{n,n-1}\), \(\nu\vdash m=n-1\) has \(r\ge1\) corners, and the standing
assumption of Section~\ref{sec:flagsPsi} holds for \(\Psi=\Psi_\nu\): (DF) holds at the
fixed points \((\nu-c\subset\nu)\). Let \(\Phi=g^{-1}(\Lambda)\), which \(h\) maps
isomorphically onto \(\Psi\) (Section~\ref{sec:free}). We work over a neighborhood of
\(\Lambda\) in \(P_1\), so small that \(h\) maps its inverse image in \(\cT\) into
\(D^{\rm DF}\). There \(\mathcal S=h^*\MM_{(n-1)}\) by Theorem~\ref{thm:raise}(3).

\subsection{Modifications}
For a vector bundle \(\mathcal V\) on \(P_1\) write \(\mathcal V_E=\mathcal V/s\mathcal V\), and
\(g^*\mathcal V\) for the pullback of \(\mathcal V_E\) to \(\cT\); so
\(g_*g^*\mathcal V=\mathcal V_E\) by Theorem~\ref{thm:raise}(1). For a subsheaf
\(\mathcal A\subset g^*\mathcal V\), the \emph{modification} of \(\mathcal V\) by
\(\mathcal A\) is
\[
 \mathcal A^\natural=\{v\in\mathcal V:\ v|_E\in g_*\mathcal A\},\qquad\text{so that}\quad
 s\mathcal V\subset\mathcal A^\natural\subset\mathcal V\quad\text{and}\quad
 \mathcal A^\natural/s\mathcal V=g_*\mathcal A .
\]
For example \(\MM'=\mathcal S^\natural\) in \(\WW^-\), by Theorem~\ref{thm:raise}(2). We say
that a vector bundle on \(\cT\) is \emph{of type \(\mathfrak T\)}, respectively \emph{of type
\(\mathfrak T^\vee\)}, if its restriction to \(\Phi\) lies in
\(\operatorname{add}(\mathfrak T)\), respectively in \(\operatorname{add}(\mathfrak T^\vee)\).
Each type is closed under extensions (Section~\ref{sec:split}).

\begin{lemma}[Modifications]\label{lem:mod}
Let \(\mathcal A\subset g^*\mathcal V\) be a subbundle. All statements are meant near \(\Lambda\),
after shrinking the neighborhood, as the types are tested on the fiber \(\Phi\).
\begin{enumerate}
\item If \(\mathcal A\) is of type \(\mathfrak T^\vee\), then \(R^ig_*\mathcal A=0\) for
\(i>0\), and \(\mathcal V/\mathcal A^\natural=g_*(g^*\mathcal V/\mathcal A)\). If moreover
\(g^*\mathcal V/\mathcal A\) is of type \(\mathfrak T\), then \(\mathcal A^\natural\) is
locally free.
\item Let \(k\colon\mathcal V\to\overline{\mathcal V}\) be a surjection of vector bundles
with kernel \(\mathcal V_1\). Suppose that \(k\colon\mathcal A\to g^*\overline{\mathcal V}\)
has constant rank, with image \(\overline{\mathcal A}\), and that its kernel
\(\mathcal A_1=\mathcal A\cap g^*\mathcal V_1\) is of type \(\mathfrak T^\vee\). Then
\[
 \mathcal A^\natural\cap\mathcal V_1=\mathcal A_1^\natural\qquad\text{and}\qquad
 k(\mathcal A^\natural)=\overline{\mathcal A}^\natural .
\]
Here \(\mathcal A_1^\natural\) and \(\overline{\mathcal A}^\natural\) are the modifications of
\(\mathcal V_1\) and of \(\overline{\mathcal V}\). So if \(\mathcal A^\natural\) and
\(\overline{\mathcal A}^\natural\) are locally free, then \(\mathcal A_1^\natural\) is a
subbundle of \(\mathcal A^\natural\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The conormal bundle of \(\Phi\) in \(\cT\) is a sum of trivial bundles and copies of
\(\Theta\), and \((\Lambda^a\Theta)^\vee\cong\Lambda^{r-1-a}\Theta(-1)\). So the vanishing
follows from the theorem on formal functions and \(0\)-regularity, as in
Corollary~\ref{cor:loosen}. It gives \(\mathcal V/\mathcal A^\natural=\mathcal V_E/g_*\mathcal A
=g_*(g^*\mathcal V/\mathcal A)\). If \(\mathcal Q=g^*\mathcal V/\mathcal A\) is of type
\(\mathfrak T\), it is a sum of bundles \(\Lambda^a\tilde\Theta\) near \(\Phi\), by
Lemma~\ref{lem:rigid}(2) and Remark~\ref{rem:rigidT}. Then \(g_*\mathcal Q\) is a sum of
modules \(\pi^*M_a\), which are maximal Cohen--Macaulay over \(\OO_E\)
(Lemma~\ref{lem:det}). So \(\mathcal V/\mathcal A^\natural\) has projective dimension one
over the smooth scheme \(P_1\), and \(\mathcal A^\natural\) is locally free.

(2) A section of \(\mathcal V_1\) lies in \(\mathcal A^\natural\) if and only if its
restriction to \(E\) lies in \(g_*\mathcal A\cap g_*g^*\mathcal V_1=g_*\mathcal A_1\). This
is the first equality. Clearly \(k(\mathcal A^\natural)\subset\overline{\mathcal A}^\natural\).
Let \(b\) be a section of \(\overline{\mathcal A}^\natural\). Since \(R^1g_*\mathcal A_1=0\)
by (1), the map \(g_*\mathcal A\to g_*\overline{\mathcal A}\) is surjective, so \(b|_E\) is
the image of a section of \(g_*\mathcal A\subset\mathcal V_E\). Lift this section to a
section \(v\) of \(\mathcal V\). Then \(v\in\mathcal A^\natural\), and \(b-k(v)\) vanishes on
\(E\), so it lies in \(s\overline{\mathcal V}=k(s\mathcal V)\subset k(\mathcal A^\natural)\).
For the last statement, \(\mathcal A^\natural/\mathcal A_1^\natural\cong
\overline{\mathcal A}^\natural\).
\end{proof}

\subsection{The colorings as a modification}
On \(P_1\) let \(\mathcal U^-_\rho=\Hom_{\fS_{n-1}}(S^\rho,\PPB^-)\), so that
\(\WW^-=\bigoplus_\rho S_\rho(V)\otimes\mathcal U^-_\rho\). On \(\cT\) we have
\(g^*\mathcal U^-_\rho=h^*\mathcal U_\rho\), which contains the flag pieces
\(h^*\mathcal U^{(c)}_\rho\) of Section~\ref{sec:flagsPsi}. For \(\theta\vdash n\) and a part
size \(c\) of \(\theta\) let
\[
 \mathcal U'_\theta=\bigoplus_d\mathcal U^-_{\theta^{\downarrow d}}\ \supset\
 \mathcal U'_{\theta,\le c}=\bigoplus_{d\le c}\mathcal U^-_{\theta^{\downarrow d}},
\]
as in Section~\ref{sec:pieri}. So \(V\otimes\WW^-=\bigoplus_\theta S_\theta(V)\otimes
\mathcal U'_\theta\), and \(\Xi_V\) induces maps
\(\xi_\theta\colon\mathcal U_\theta\to\mathcal U'_\theta\). Let
\(k_c\colon\mathcal H_{c-1,\theta\smallsetminus c}(\WW^-)\to\mathcal U'_{\theta,\le c}\) be
the surjection of vector bundles given by Lemma~\ref{lem:pierimod}(1), where
\(\mathcal H_{j,\mu}=\Hom_\sL(L(j,\mu),\,\cdot\,)\).

For a subsheaf \(X\) of a \(GL(V)\)-equivariant sheaf, let \(GL(V)\cdot X\) be the
subsheaf generated by the translates \(\gamma X\), \(\gamma\in GL(V)\); it is the image of
\(U_{\le k}(\mathfrak{gl}(V))\otimes X\) for \(k\) large.

\begin{lemma}\label{lem:coker}
Let \(\mathcal C=GL(V)\cdot(\ell\otimes\mathcal S)\subset g^*(V\otimes\WW^-)\).
\begin{enumerate}
\item \(\mathcal C\) is a subbundle. Its fiber at a point over \(y\in D^{\rm DF}\) is
\(GL(V)\cdot(\ell\otimes M_y)\), of dimension \(c_0(M_y)\).
\item \(\Xi_V(\WW)=\mathcal C^\natural\) in \(V\otimes\WW^-\). Hence
\(\xi_\theta(\mathcal U_\theta)=\mathcal C_\theta^\natural\) in \(\mathcal U'_\theta\) for every
\(\theta\vdash n\), where \(\mathcal C=\bigoplus_\theta S_\theta(V)\otimes\mathcal C_\theta\)
with \(\mathcal C_\theta\subset g^*\mathcal U'_\theta\).
\item For every part size \(c\) of \(\theta\), the intersection
\(\mathcal C_{\theta,\le c}=\mathcal C_\theta\cap g^*\mathcal U'_{\theta,\le c}\) is a
subbundle, and its image in \(g^*\mathcal U^-_{\theta^{\downarrow c}}\) is
\(h^*\mathcal U^{(c-1)}_{\theta^{\downarrow c}}\). So \(\mathcal C_{\theta,\le c}\) and
\(\mathcal C_\theta/\mathcal C_{\theta,\le c}\) are of type \(\mathfrak T^\vee\), and the
quotient of \(g^*(\mathcal U'_\theta/\mathcal U'_{\theta,\le c})\) by
\(\mathcal C_\theta/\mathcal C_{\theta,\le c}\) is of type \(\mathfrak T\).
\item The map \(k_c\) takes \(\mathcal H_{c-1,\theta\smallsetminus c}(\mathcal S)\) onto
\(\mathcal C_{\theta,\le c}\), with a kernel of type \(\mathfrak T^\vee\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The fiber of \(\mathcal S\) at a point over \(y\) is \(M_y\).
Lemmas~\ref{lem:pierimod}(2) and~\ref{lem:conjcount} give
\(\dim GL(V)\cdot(\ell\otimes M_y)\ge c_0(M_y)=\dim(S^2V\otimes V^{\otimes(n-2)})\).
For the upper bound, the dimension of \(GL(V)\cdot(\ell\otimes M_{y'})\),
\(y'\in\PFH_{n-1,n-2}\), is the rank of the map of vector bundles
\(U_{\le k}(\mathfrak{gl}(V))\otimes\ell\otimes\MM_{(n-1)}\to V\otimes\WW_{(n-1)}\), so it is
at most its value at a point \(y'\notin E_{(n-1)}\), where the rank is the same for all
such points. There \(M_{y'}=\ell\otimes W^-_{y'}\),
and \(GL(V)\cdot(\ell\otimes\ell\otimes W^-_{y'})=S^2V\otimes W^-_{y'}\) has
dimension \(\dim S^2V\otimes V^{\otimes(n-2)}\). So the rank is constant, and
\(\mathcal C\) is a subbundle. In particular the hypothesis of
Lemma~\ref{lem:pierimod}(3) holds for every \(M_y\) and every \(\theta\).

(2) Since \(\Xi_V\Xi'_V=s\), we have \(s(V\otimes\WW^-)\subset\Xi_V(\WW)\). Let
\(C=\Xi_V(\WW)/s(V\otimes\WW^-)\subset(V\otimes\WW^-)_E\). We show that \(C=g_*\mathcal C\).

The two agree at the generic point of \(E\). Indeed, by
Lemma~\ref{lem:marked-divisor}, \'etale locally there \(I_{n-1}\) has \(n-1\)
distinct points, one of which is the mark \(p\); the fibers of \(V\otimes\WW^-\) are
\(V\otimes V^{\otimes(n-1)}\), with one factor for the mark and one for each point; and a
function on \(Z\) is a family of functions on the sheets which agree modulo \(s\) on the
two sheets through each point. So \(\Xi_V(\WW)\) consists of the tensors whose
restriction to \(E\) is symmetric in the factors of the mark and of \(p\). On the other
hand \(\mathcal S=\ell\otimes V^{\otimes(n-2)}\) there, with \(\ell\) in the factor of \(p\),
and \(GL(V)\cdot(\ell\otimes\ell)=S^2V\).

A section of \(g^*(V\otimes\WW^-)\) that lies in the subbundle \(\mathcal C\) at the
generic point lies in \(\mathcal C\). So \(C\subset g_*\mathcal C\). The quotient
\(g_*\mathcal C/C\) vanishes at the generic point of \(E\), and it is a submodule of
\((V\otimes\WW^-)_E/C=\operatorname{coker}\Xi_V\). The latter is the cokernel of an injective
map of vector bundles of the same rank on the smooth scheme \(P_1\), and \(s\)
annihilates it. So it is maximal Cohen--Macaulay over \(\OO_E\), hence torsion-free, as
\(E\) is integral. Therefore \(C=g_*\mathcal C\).

(3) By (1) and Lemma~\ref{lem:pierimod}(3), at every point the fiber of \(\mathcal C_\theta\)
meets the fibers of the \(g^*\mathcal U'_{\theta,\le d}\) in subspaces whose images in the
fibers of \(g^*\mathcal U^-_{\theta^{\downarrow d}}\) are those of
\(h^*\mathcal U^{(d-1)}_{\theta^{\downarrow d}}\). These have constant dimensions. So
\(\mathcal C_\theta\) is filtered by the subbundles \(\mathcal C_{\theta,\le d}\), with the
quotients \(h^*\mathcal U^{(d-1)}_{\theta^{\downarrow d}}\), and
\(g^*\mathcal U'_\theta/\mathcal C_\theta\) is filtered by the images of the
\(g^*\mathcal U'_{\theta,\le d}\), with the quotients
\(h^*(\mathcal U_{\theta^{\downarrow d}}/\mathcal U^{(d-1)}_{\theta^{\downarrow d}})\).
Theorem~\ref{thm:addT} gives the types; for \(d-1=0\) the piece is \(0\) and the quotient is
\(h^*\mathcal U_\rho\), which is trivial on \(\Phi\), hence of both types.

(4) By (DF) at the level \(n-1\), the bundle
\(\mathcal H=\mathcal H_{c-1,\theta\smallsetminus c}(\mathcal S)\) has the filtration by the
subbundles \(\mathcal H_{\ge\rho}=\mathcal H_{c-1,\theta\smallsetminus c}(h^*(\MM_{(n-1)}\cap
\WW_{\ge\rho}))\), with quotients \(h^*\mathcal U^{(e)}_\rho\), \(e=c(\theta\smallsetminus c)\).
By (1) and Lemma~\ref{lem:pierimod}(3), the fiber of \(k_c\) maps onto the fiber of
\(\mathcal C_{\theta,\le c}\), and the dimension of its kernel meets each \(\mathcal H_{\ge\rho}\)
in a constant dimension, namely the sum of the ranks of the \(\mathcal U^{(e)}_{\rho'}\) over
\(\rho'\ge\rho\), \(\rho'\not\subset\theta\). So the kernel is a bundle, filtered by the
subbundles \(\ker k_c\cap\mathcal H_{\ge\rho}\), whose quotients are the bundles
\(h^*\mathcal U^{(e)}_\rho\) with \(\rho\not\subset\theta\). By Theorem~\ref{thm:addT} and
closure under extensions, the kernel is of type \(\mathfrak T^\vee\).
\end{proof}

\subsection{The flag at a fixed point}

\begin{theorem}\label{thm:mid}
Under the standing assumption of this section, (DF) holds at \(\Lambda\). More
precisely, near \(\Lambda\), for every \(\kappa\vdash n\) and every part size \(c\) of
\(\kappa\), the image of \(p_{\kappa,c}\colon\mathcal H_{c,\kappa\smallsetminus c}(\MM)\to
\mathcal U_\kappa\) is
\[
 \mathcal U^{(c)}_\kappa=\xi_\kappa^{-1}\big(\mathcal U'_{\kappa,\le c}\big),
\]
a subbundle of \(\mathcal U_\kappa\) of the rank of \(\mathcal U'_{\kappa,\le c}\).
\end{theorem}

\begin{proof}
\emph{The subbundle.} By Lemma~\ref{lem:coker}(2),
\(\xi_\kappa(\mathcal U_\kappa)=\mathcal C_\kappa^\natural\). Apply
Lemma~\ref{lem:mod}(2) to \(\mathcal A=\mathcal C_\kappa\) and the projection of
\(\mathcal U'_\kappa\) with kernel \(\mathcal U'_{\kappa,\le c}\). By
Lemma~\ref{lem:coker}(3) its hypotheses hold, and
\[
 \mathcal C_\kappa^\natural\cap\mathcal U'_{\kappa,\le c}=\mathcal C_{\kappa,\le c}^\natural,
 \qquad
 \mathcal C_\kappa^\natural/\mathcal C_{\kappa,\le c}^\natural=
 (\mathcal C_\kappa/\mathcal C_{\kappa,\le c})^\natural .
\]
The last sheaf is locally free by Lemma~\ref{lem:mod}(1) and Lemma~\ref{lem:coker}(3). So
\(\mathcal U^{(c)}_\kappa\) is a subbundle of \(\mathcal U_\kappa\). Outside \(E\) the map
\(\xi_\kappa\) is an isomorphism, which gives the rank.

\emph{The image.} Since \(\Xi_V\) maps \(\MM\) isomorphically onto \(\ell\otimes\MM'\) and
\(\MM'=\mathcal S^\natural\), it identifies
\(\mathcal H_{c,\kappa\smallsetminus c}(\MM)\) with
\(\mathcal H_{c-1,\kappa\smallsetminus c}(\MM')=
\mathcal H_{c-1,\kappa\smallsetminus c}(\mathcal S)^\natural\), a modification
of \(\mathcal H_{c-1,\kappa\smallsetminus c}(\WW^-)\). As \(\Xi_V\) commutes with the
isotypic projections, \(\xi_\kappa\circ p_{\kappa,c}\) becomes the restriction of \(k_c\). By
Lemma~\ref{lem:coker}(4) and Lemma~\ref{lem:mod}(2),
\[
 k_c\big(\mathcal H_{c-1,\kappa\smallsetminus c}(\mathcal S)^\natural\big)=
 \mathcal C_{\kappa,\le c}^\natural=\xi_\kappa\big(\mathcal U^{(c)}_\kappa\big).
\]
So the image of \(p_{\kappa,c}\) is \(\mathcal U^{(c)}_\kappa\).

\emph{Conclusion.} The fiber map of \(p_{\kappa,c}\) at a point factors as a surjection onto
the fiber of the image sheaf, followed by an injection into \(U_\kappa\), because the image
is a subbundle. So the rank of \(p_{\kappa,c}\) is the rank of \(\mathcal U^{(c)}_\kappa\), which is
constant near \(\Lambda\). Proposition~\ref{prop:criterion} gives (DF) at \(\Lambda\).
\end{proof}

\begin{remark}\label{rem:mid}
(1) Once (DF) is known at the level \(n\), the flag pieces of Theorem~\ref{thm:DF} are
subbundles on all of \(P_1\), and a subbundle is determined by its restriction to a
dense open set. So \(\mathcal U^{(c)}_\kappa=\xi_\kappa^{-1}(\mathcal U'_{\kappa,\le c})\)
everywhere, as an equality of subsheaves, since the right side is saturated, being the
kernel of a map to a torsion-free sheaf. Thus a homomorphism \(u\colon S^\kappa\to\PPB\)
lies in \(\mathcal U^{(c)}_\kappa\) if and only if the restriction of \(u(S^\kappa)\) to the
sheet \(W_n\) has only the \(\fS_{n-1}\)-types \(\kappa^{\downarrow d}\) with \(d\le c\). This
concerns sections: at points of \(E\) the fiberwise preimage can be larger.

(2) The proof of Theorem~\ref{thm:mid} uses (A) at the level \(n\) only through
Proposition~\ref{prop:criterion}. Without (A), let \(M_\Lambda\) be the image of the
fiber of \(\MM\) in \(W_\tau\). The first two steps and the proof of
Proposition~\ref{prop:criterion} show that
\(\dim\operatorname{gr}_\kappa M_\Lambda\) is at least its generic value for every
\(\kappa\), the ranks of the \(p_{\kappa,c}\) being those of fiber maps of coherent sheaves.
So \(\dim M_\Lambda\ge\rk\MM\). Always \(\dim M_x\le\rk\MM\), with equality exactly when
\(\WW/\MM\) is locally free at \(x\), as \(P_1\) is reduced. That is (A) at \(\Lambda\), and
Lemma~\ref{lem:fixedpts} passes from fixed points to all points. Thus the induction
of Corollary~\ref{cor:DFall} also proves Theorem~\ref{thm:tighten}, from (A) and (DF) at
the lower levels.
\end{remark}

\begin{example}\label{ex:mid}
Take \(\Lambda=((2,1)\subset(2,2))\), so \(\nu=(2,1)\), \(r=2\), and
\(\Psi=\Psi_\nu\cong\PP^1\) has the fixed points \(\Lambda'=((1,1)\subset(2,1))\) and
\(\Lambda''=((2)\subset(2,1))\). Expanding \(y\tF_{\Lambda'}\) and \(y\tF_{\Lambda''}\) (see the
running example after Lemma~\ref{lem:raising-id}) in the characters
\(\ch D_c(\theta)\) shows that
\begin{gather*}
 M_{\Lambda'}\sim D_3(3)+q\,D_1(2,1)+t\,D_2(2,1)+qt\,D_1(1,1,1),\\
 M_{\Lambda''}\sim D_3(3)+t\,D_1(2,1)+q\,D_2(2,1)+qt\,D_1(1,1,1)
\end{gather*}
in the Grothendieck group of graded \(\sP\)-modules. So every flag piece
\(\mathcal U^{(c)}_\rho\), \(c>0\), is all of \(U_\rho\otimes\OO\), except
\(\mathcal U^{(1)}_{(2,1)}\cong\OO_{\PP^1}(-1)\), computed at the end of
Section~\ref{sec:flagsPsi}.

For \(\kappa=(2,2)\) the only part size is \(2\), the bundle
\(\mathcal U'_\kappa=\mathcal U^-_{(2,1)}\) has rank two, and
\(\mathcal C_\kappa=h^*\mathcal U^{(1)}_{(2,1)}\) is a line bundle, with
\(g^*\mathcal U'_\kappa/\mathcal C_\kappa\cong\tilde\Theta\). By Lemma~\ref{lem:mod}(1) and
Lemma~\ref{lem:det}(2), the cokernel of \(\xi_\kappa\) is
\(g_*\tilde\Theta\cong\operatorname{coker}\varphi^T\). Both \(\xi_\kappa\) and \(\varphi^T\)
are minimal presentations of this module, as it needs two generators. So up to
isomorphisms of its source and target, \(\xi_\kappa\) is the matrix \(\varphi^T\) of the
local model, and \(\xi_\kappa\) vanishes at \(\Lambda\). An entry of weight \(w\) relates
a weight \(\alpha\) of the source to the weight \(\alpha/w\) of the target. The entries
have the weights \(t,\ t^2/q,\ q^2/t,\ q\) (Corollary~\ref{cor:model}(4)), and the
target \(U_{(2,1)}\) has the weights \(q\) and \(t\). So the fiber of
\(\mathcal U_{(2,2)}\) at \(\Lambda\) has the weights \(q^2\) and \(t^2\): this is the entry
\(q^2+t^2\) of Table~\ref{tab:running}.

For \(\kappa=(3,1)\) we have
\(\mathcal U'_\kappa=\mathcal U^-_{(3)}\oplus\mathcal U^-_{(2,1)}\), with
\(\mathcal U^{(0)}_{(3)}=0\) and \(\mathcal U^{(2)}_{(2,1)}=\mathcal U_{(2,1)}\). So
\(\mathcal C_{\kappa,\le1}=0\), and
\(\mathcal U^{(1)}_{(3,1)}=\xi_\kappa^{-1}(\mathcal U^-_{(3)})\) is the image of
\(\mathcal U^-_{(3)}\otimes\LL_1\) under the transfer, as \(\Xi_V\Xi'_V=s\). Its fiber at
\(\Lambda\) has the weight \(qt\) of \(\LL_1\). The quotient
\(\mathcal U_{(3,1)}/\mathcal U^{(1)}_{(3,1)}\) is the modification of
\(\mathcal U^-_{(2,1)}\) by \(g^*\mathcal U^-_{(2,1)}\), that is,
\(\mathcal U^-_{(2,1)}\) itself, with the character \(q+t\) at \(\Lambda\). These are the two
entries for \(\theta=(3,1)\) in Table~\ref{tab:running}.
\end{example}

\section{The induction}\label{sec:induction}

\begin{corollary}\label{cor:DFall}
For every \(n\ge1\),
(DF) holds at every point of \(\PFH_{n,n-1}\), and (C) holds at every fixed point:
\(M_\Lambda\) has a Demazure flag in which \(D_c(\theta)\) occurs with graded multiplicity
\(\tK_{(c-1;\theta\smallsetminus c),\Lambda}\). In particular,
\(K_{\Omega\Lambda},\tK_{\Omega\Lambda}\in\NN[q,t]\) for all \(\Omega,\Lambda\).
\end{corollary}

\begin{proof}
Fix \(n_0\) and \(V\) with \(\dim V'\ge n_0\) as in Section~\ref{sec:pmod}; we argue by
induction on \(n\le n_0\). At the level \(1\), \(\PFH_{1,0}\cong D\) (the ideal of a point of \(D\)),
the only partition is \(\kappa=(1)\), and \(W_{\ge(1)}=W\), so (DF) holds trivially.
Suppose (DF) holds at every point of \(\PFH_{n-1,n-2}\), \(n\ge2\). Every fixed point of
\(\PFH_{n,n-1}\) is \((\nu\subset\nu+b)\) with \(\nu\vdash n-1\) nonempty, so
Theorem~\ref{thm:mid} gives (DF) at every fixed point, and Corollary~\ref{cor:DFfixed} gives
it at every point. Then (C) at the fixed points is Theorem~\ref{thm:DF}, and the
positivity is Corollary~\ref{cor:DFformula}. Since \(n_0\) is arbitrary, this holds for
all \(n\).
\end{proof}

\section*{Acknowledgments}
A generative AI system was used to develop the proof. OpenAI Codex was
used to audit and revise the manuscript.

\end{document}